\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,booktabs,amsmath,amssymb,amsthm,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage[titles]{tocloft}
\usepackage{hyperref}

\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\hypersetup{
    colorlinks=true,
    citecolor=citeblue,
    linkcolor=black,
    urlcolor=urlgreen,
    bookmarksnumbered=true,
    pdflang=en,
    pdftitle={Moufang geometry III: Octonions and quantum rigidity},
    pdfauthor={T. Banica and S. Pineda Montoya}
}

\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremB}{Theorem B}
\newtheorem*{theoremC}{Theorem C}
\newtheorem*{theoremD}{Theorem D}
\newtheorem*{theoremE}{Theorem E}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\ifdefined\pdfinfoomitdate
    \pdftrailerid{}
\fi

\title{Moufang geometry\\III: Octonions and quantum rigidity}
\author{T. Banica and S. Pineda Montoya}
\date{}

\begin{document}

\maketitle

\begin{abstract}
The universal unitary symmetry group of the $d$-th tensor power of the complexified octonions is $G_2^d\rtimes S_d$. We recover the ordinary flip from multiplication and its adjoint. For cocycle twists we determine all irreducible matrix sizes and the effect of an associative factor. The generating characters lead to classical and free compound Poisson laws. Among binary sign products with alternating trilinear associator we find exactly $11$ classes with classical symmetry through dimension $256$.
\end{abstract}

\begin{figure}[!b]
\footnotesize
\raggedright
\rule{.28\textwidth}{.4pt}\par
\vspace{2pt}
\end{figure}

\begingroup
\color{linkred}
\hypersetup{linkcolor=linkred}
\setlength{\cftbeforesecskip}{0pt}
\addtolength{\baselineskip}{1pt}
\tableofcontents
\endgroup

\setlength{\parskip}{1.8pt}
\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}

The real octonions have automorphism group $G_2$~\cite{Baez}. Can we get more symmetries if the entries of a change of basis are themselves matrices?

The $8$ basis units and their negatives form a loop, with a unit and bijective left and right translations. By alternativity it satisfies the Moufang identity~\cite{Moufang}
$$(xy)(zx)=(x(yz))x$$
for all $x,y,z$.

The part of the complex loop algebra where the central sign acts by $-1$ gives the complexified octonions. We take $d\ge1$ copies
$$A_d=(\mathbb O\otimes_{\mathbb R}\mathbb C)^{\otimes d},\qquad \dim_{\mathbb C}A_d=8^d$$
with componentwise product $m$ and the orthonormal tensor basis. Acting on each copy and permuting the copies gives $G_2^d\rtimes S_d$.

To multiply columns $a,c$ of a unitary $U$ with entries in a $C^*$-algebra $B$, we use
$$(U\boxtimes U)_{(i,j),(a,c)}=U_{ia}U_{jc}$$
in this order. Must the entries commute?

\begin{samepage}
\begin{theoremA}
For any unitary $U$ on $A_d$ with entries in $B$ we have
$$m(U\boxtimes U)=Um\quad\Longrightarrow\quad U_{ia}^*=U_{ia},\qquad [U_{ia},U_{jc}]=0$$
for all indices in a real orthonormal basis. More precisely, for each such multiplicative $U$ there is a unique $*$-homomorphism
$$\pi:C(G_2^d\rtimes S_d)\to B,\qquad \pi(x_{ia})=U_{ia}$$
where $x$ is the coordinate matrix for factor automorphisms and permutations. Thus $G_2^d\rtimes S_d$ is the universal unitary quantum automorphism group of the product.
\end{theoremA}
\end{samepage}

This requires no coproduct on $B$ or real structure on $U$. Comparing $(xy)z$ with $x(yz)$ singles out the imaginary directions in the individual factors. To prove commutativity we must also recover the flip $x\otimes y\to y\otimes x$ from the product and its adjoint. Already for $d=2$ this uses products of imaginary units from different copies.

What if we change some signs in the table? Label the basis units in each copy by $\mathbb F_2^3$, so $e_ae_c=\pm e_{a+c}$ on $K=(\mathbb F_2^3)^d$. More generally we can multiply each entry by a phase. For a normalized circle-valued $2$-cocycle $p$ on $K$ put
$$m^p(e_a,e_c)=p(a,c)m(e_a,e_c),\qquad (-1)^{b_p(a,c)}=\frac{p(a,c)}{p(c,a)}$$
so the cocycle leaves the associator sign unchanged. The alternating binary form $b_p$ records the change in phase when we exchange $a,c$.

What matrix sizes allow passage between $2$ twists? We call a solution irreducible if the commutant of its entries and their adjoints consists of scalars.

\begin{samepage}
\begin{theoremB}
For $2$ such cocycles $p,q$ the universal coefficient algebra $\mathcal B(p,q)$ of the unitary solutions of
$$m^q(U\boxtimes U)=Um^p$$
has irreducible representations of precisely the dimensions $2^j$ for integers $j$ satisfying
$$\min_{\rho\in\mathrm{GL}(3,2)^d\rtimes S_d} \operatorname{rank}(b_p+\rho^*b_q) \ \le\ 2j\ \le\ \operatorname{rank} b_p+\operatorname{rank} b_q$$
where $\rho^*b_q(a,c)=b_q(\rho a,\rho c)$ and the ranks are over $\mathbb F_2$.
\end{theoremB}
\end{samepage}

For $d=1$, $p=1$ and $q(a,c)=(-1)^{a_1c_2}$ the ranks are $0$ and $2$. Thus the smallest solution uses $2\times2$ matrices. What if we tensor both products with an associative algebra?

\begin{samepage}
\begin{theoremC}[Associative amplification]
Let $D$ be a complex finite-dimensional $C^*$-algebra with $\dim D>1$, equipped with the normalized regular trace metric. Write $A^p=(A_d,m^p)$ and $A^q=(A_d,m^q)$. Let $\mathcal B_D(p,q)$ denote the universal coefficient algebra for unitary multiplicative matrices from $D\otimes A^p$ to $D\otimes A^q$. Its finite-dimensional irreducible representations have dimensions
$$\{\dim\pi:\pi\in\operatorname{Irr}(\mathcal B_D(p,q)),\ \dim\pi<\infty\}=\{k,2k,3k,\ldots\}$$
where $k$ is the least coefficient dimension for the original pair $A^p,A^q$.
\end{theoremC}
\end{samepage}

In our example, already $D=\mathbb C^2$ gives every even size.

Consider now the automorphism case $p=q$. On the imaginary directions of the individual copies we have a space of dimension $7d$. Call the trace of the action on this space $\chi_d$. Write $\mu$ for the law of the ordinary $7$-dimensional character of $G_2$ under Haar measure, with moments $a_j$. The following comparison uses the same $a_j$ on both sides.

\begin{samepage}
\begin{theoremD}
For every choice of twist, the Haar moments satisfy
$$\lim_{d\to\infty}h(\chi_d^r)=\sum_{\pi\in\mathcal P(r)}\prod_{B\in\pi}a_{\#B}$$
where $\mathcal P(r)$ consists of all partitions. Equality with the limit holds through order $2d+1$, with first deficit $(2d+1)!!$ at order $2d+2$. For one twisted copy tensored with $\mathbb C^l$, $l\ge4$, the character $\chi$ on the $7l$ imaginary directions satisfies
$$h(\chi^r)=\sum_{\pi\in NC(r)}\prod_{B\in\pi}a_{\#B}$$
where the sum is over noncrossing partitions. The $2$ laws are the classical and free compound Poisson laws with intensity $1$ and jump distribution $\mu$.
\end{theoremD}
\end{samepage}

Finally, how special are the octonions? Consider any multiplication table
$$e_xe_y=(-1)^{f(x,y)}e_{x+y},\qquad x,y\in\mathbb F_2^n$$
with $e_0=1$, orthonormal basis and alternating trilinear associator exponent $A$, defined by $(e_xe_y)e_z=(-1)^{A(x,y,z)}e_x(e_ye_z)$. We say that the symmetry is classical when every unitary multiplicative matrix has commuting entries.

\begin{samepage}
\begin{theoremE}
For $0\le n\le8$ the numbers of products with classical symmetry, up to unitary isomorphism, are
$$
\begin{array}{|c|rrrrrrrrr|}\hline
 2^n&1&2&4&8&16&32&64&128&256\\ \hline
 \text{Classes}&1&1&1&1&0&0&1&0&6\\ \hline
\end{array}
$$
Through dimension $128$ the list is $\mathbb C$, $\mathbb C^2$, $M_2(\mathbb C)$, the complexified octonions and their tensor square. In dimension $256$ there are $3$ pairs, coming from traceless $3\times3$ matrices over $\mathbb F_2$, traceless Hermitian $3\times3$ matrices over $\mathbb F_4$ and the even part of an octonion tensor cube.
\end{theoremE}
\end{samepage}

In the first $2$ pairs the squares are given by $e_x^2=(-1)^{P(x)}1$ with $P=\det$ or $P=\det+e_2$, where $e_2$ is the second coefficient of the characteristic polynomial. Thus a question about the symmetry of the octonions leads to the determinant of a matrix.

Aranda-Orna and C\'ordova-Mart\'inez~\cite{AC} treated classical automorphisms of tensor products of Cayley algebras, including at the scheme level. The need to recover the flip comes from working with planar operations as in Jones~\cite{Jones} and, for coactions, in \cite{Banica}. Kuperberg's webs~\cite{Kup} describe the planar operations for $G_2$.

For twists of associative finite group algebras see \cite{BBC}. Bichon and Yuncken~\cite{BY} develop evaluation representations for twists of compact groups. Gromada~\cite{Gromada} studies twists and quantum isomorphism of graphs. Here the source and target phases can differ. The rank bounds depend on the supports of classical automorphisms.

The paper is organized as follows. Sections 1-3 deal with the $2$ bracketings, the flip on the generating space and the classical symmetry group. Sections 4-5 treat the universal model and its irreducible representations, including prescribed signs. Sections 6-7 study associative factors. Section 8 gives examples and an application to ribbon graphs. Sections 9-10 concern intertwiners, character laws and a basis of diagrams. Section 11 classifies the binary products with classical symmetry through dimension $256$. Section 12 describes the computational checks.

\medskip
\noindent{\em Acknowledgements.} OpenAI ChatGPT and Codex assisted with the mathematical exploration, the proofs, the computer programs and the preparation of the manuscript. Anthropic Claude helped with the reports, sometimes leading to new theorems. We are very grateful to both.

\section{The 2 bracketings}\label{sec:overlap}

We use the real octonion algebra $\mathbb O$ and put
$$A_d=(\mathbb O\otimes_{\mathbb R}\mathbb C)^{\otimes d}, \qquad d\geq 1$$
The product $m$ is componentwise on pure tensors and complex bilinear. The inner product is the Hermitian extension of the tensor product of the real Euclidean forms, linear in its first variable. We write $b$ for the complex \emph{bilinear} extension of the real form. In a real orthonormal basis its matrix is the identity. Adjoints of maps throughout the proof use the Hermitian structure.

\medskip
\noindent\textit{A sign model and its metric.} The octonion multiplication can be written as a twisted group multiplication on $\mathbb F_2^3$, as in Albuquerque and Majid~\cite{AM} and Basak~\cite{Basak}. We give the signs in our basis to keep track of the metric as well. We calculate sign exponents over $\mathbb F_2$.

\begin{samepage}
\begin{lemma}\label{lem:oct-model}
There is a real orthonormal basis $(e_x)_{x\in\mathbb F_2^3}$ of $\mathbb O$, with $e_0=1$, in which
$$e_xe_y=\pm e_{x+y},\qquad (e_xe_y)e_z=(-1)^{\det(x,y,z)}e_x(e_ye_z)$$
For imaginary octonions write $xy=-b(x,y)1+x\times y$. Then $\times$ is alternating and
$$b(x\times y,x\times y)=b(x,x)b(y,y)-b(x,y)^2$$
The latter identities extend by complexification.
\end{lemma}
\end{samepage}

\begin{proof}
Use the Cayley-Dickson product
$$(p,q)(r,t)=(pr-\bar t q,tp+q\bar r) \quad(p,q,r,t\in\mathbb H)$$
The sum of the squared norms of the $2$ components is $(|p|^2+|q|^2)(|r|^2+|t|^2)$, since the cross terms are $-2\operatorname{Re}(pr\bar q t)$ and $2\operatorname{Re}(tpr\bar q)$, which cancel by cyclic invariance of the real part in $\mathbb H$. Conjugation is $(p,q)\to(\bar p,-q)$, so an imaginary element squares to the negative of its squared norm. Polarization gives $xy+yx=-2b(x,y)1$ on imaginary elements. As $\overline{xy}=\bar y\bar x$, the remaining part is imaginary and alternating. The norm formula now gives the cross product norm identity.

For $a=(a_1,a_2)\in\mathbb F_2^2$ let $h_a=i^{a_1}j^{a_2}$, where $i,j$ are quaternion units. Set $e_{(a,0)}=(h_a,0)$ and $e_{(a,1)}=(0,h_a)$. Put
$$f_0(a,b')=a_1 b'_1+a_2 b'_2+a_2 b'_1,\quad [a,b']=a_1 b'_2+a_2 b'_1,\quad q_0(a)=a_1+a_2+a_1a_2$$
The multiplication sign for $h_a h_{b'}$ is $(-1)^{f_0(a,b')}$ and conjugation on $h_a$ contributes $(-1)^{q_0(a)}$. Substitution in the $4$ cases of the doubled product gives the exponent
$$f((a,r),(b',s))=f_0(a,b')+s[a,b']+r q_0(b')+rs$$
In $f(x,y)+f(x+y,z)+f(y,z)+f(x,y+z)$ the bilinear terms cancel. For $x=(a,r)$, $y=(b',s)$ and $z=(c,t)$ the remaining terms give
$$f(x,y)+f(x+y,z)+f(y,z)+f(x,y+z)=t[a,b']+s[a,c]+r[b',c]=\det(x,y,z)$$
by expansion along the last row of the matrix with columns $x,y,z$. The metric identities are polynomial on the real space and hence hold over $\mathbb C$ as stated.
\end{proof}

\medskip
\noindent\textit{Support is intrinsic.} For $x=(x_1,\ldots,x_d)\in(\mathbb F_2^3)^d$ write $e_x=e_{x_1}\otimes\ldots\otimes e_{x_d}$ and $|x|_0=\#\{i:x_i\ne 0\}$. Write $W_k$ for the span of the basis vectors of support size $k$ and $P_k$ for the orthogonal projection onto $W_k$, taking $P_k=0$ for $k>d$. Put
$$m_L=m(m\otimes\mathrm{id}),\quad m_R=m(\mathrm{id}\otimes m),\quad T=m_Lm_R^*$$
so that $T$ compares the $2$ bracketings by applying the adjoint of the right bracketing first.

\begin{samepage}
\begin{proposition}\label{prop:overlap}
The operator $T$ is self-adjoint. More precisely,
$$T=64^d\sum_{k=0}^d 4^{-k}P_k, \qquad \dim W_k=\binom dk 7^k$$
Consequently all $P_k$ are polynomials in $T$. If $\mathcal A=m_L-m_R$, then $\mathcal A\mathcal A^*=2(64^d\mathrm{id}-T)$.
\end{proposition}
\end{samepage}

\begin{proof}
Each bracketing sends a basis triple to a signed basis vector of index equal to the sum of its $3$ indices. The adjoint $m_R^*$ at $e_u$ is a signed sum over the triples $(x,y,u+x+y)$. Applying $m_L$ multiplies each coefficient by the sign of the other bracketing. By Lemma~\ref{lem:oct-model} the resulting diagonal entry is
$$\prod_{i=1}^d\left(\sum_{a,b'\in\mathbb F_2^3} (-1)^{\det(a,b',u_i)}\right)$$
A zero $u_i$ contributes $64$. For $u_i\ne 0$ the sum over $b'$ vanishes unless $a$ is $0$ or $u_i$, since a surjective linear functional on $\mathbb F_2^3$ takes its $2$ values equally often. Each of these $2$ choices contributes $8$. This proves the overlap formula, with multiplicities obtained by choosing the support and its labels in $\mathbb F_2^3-\{0\}$. The eigenvalues are distinct, so for $0\le k\le d$ one has
$$
P_k=\prod_{\substack{0\le j\le d\\j\ne k}}
 \frac{T-64^d4^{-j}\mathrm{id}}{64^d(4^{-k}-4^{-j})}
$$
Both $m_Lm_L^*$ and $m_Rm_R^*$ equal $64^d\mathrm{id}$ by counting the same triples with squared signs. Expanding the product for $\mathcal A\mathcal A^*$ proves the final identity.
\end{proof}

Thus the overlap retains exactly the support information in the associator energy. The purpose of the overlap here is to produce the spectral projections by composing multiplication and its adjoint in the given tensor order. In particular, we never assume that a permutation of $2$ tensor legs is a morphism.

The overlap spectrum is checked in \texttt{gpu.py}, with an independent implementation in \texttt{cpu2.py}. The program \texttt{overlap\_and\_flip.py} uses the cubic signs of \texttt{cubics.py}. The local comparisons use \texttt{check.py}.

\section{Recovering the ordinary flip}\label{sec:flip}

For a compact matrix quantum group the intertwiners of the tensor powers of its fundamental representation and its conjugate determine the group by Woronowicz's reconstruction theorem~\cite{WorT}. We can ask whether a single product forces the flip to be one of these maps, even without assuming that we have a quantum group action. Our coefficient algebras have an identity, which their representations preserve. Let $B$ be such an algebra and $U$ a unitary matrix on $A_d$ with entries in $B$. For matrices $X,Y$ on $2$ spaces, write $X\boxtimes Y$ for the matrix on their tensor product with entries $X_{ia}Y_{jb}$ in row $(i,j)$ and column $(a,b)$. This matrix is unitary when both inputs are unitary, since it is the product of their $2$ unitary leg matrices in the order displayed. A scalar linear map $D$ intertwines $X$ and $Y$ when $(D\otimes 1)X=Y(D\otimes 1)$. We suppress the coefficient identity in such equations. Assume
$$m(U\boxtimes U)=Um$$
Intertwiners compose and tensor in order, since scalar matrix entries commute with $B$. For unitaries they are also closed under adjoints, by taking the adjoint of the intertwining equation and multiplying by the $2$ unitary matrices. No coproduct on $B$ is used in this section.

\begin{samepage}
\begin{lemma}\label{lem:orthogonal-leg}
The matrix $U$ preserves each support space and the unit. More precisely, writing $W=W_1$ and $U_W=U|_W$, we have
$$UP_k=P_kU,\qquad U1=1,\qquad U_W^t=U_W^*=U_W^{-1}$$
so $U_W$ is orthogonal with self-adjoint entries in a real orthonormal basis.
\end{lemma}
\end{samepage}

\begin{proof}
The $2$ bracketings intertwine $U^{\boxtimes 3}$ and $U$. Using unitarity, we obtain
$$UT=Um_Lm_R^*=m_L U^{\boxtimes3}m_R^*=m_Lm_R^*U=TU$$
so the projections in Proposition~\ref{prop:overlap} commute with $U$. The action on $W_0=\mathbb C1$ is a unitary coefficient $a$. Applying the multiplication relation to $1\otimes1$ gives $a^2=a$, hence $a=1$. On $W\otimes W$ the scalar part of the product is $-b(x,y)1$, by Lemma~\ref{lem:oct-model} on each factor and by orthogonality between distinct factors. Thus the restriction of $b$ to $W$ is an intertwiner into the trivial matrix. This means $U_W^t U_W=1$, and unitarity gives $U_W^t=U_W^*$.
\end{proof}

Write $V_i\subset W$ for the imaginary subspace in the $i$-th factor with $1$ in the remaining positions. Thus $W=\bigoplus_{i=1}^d V_i$. The maps
$$\beta=P_1m|_{W\otimes W}:W\otimes W\to W, \qquad \gamma=P_2m|_{W\otimes W}:W\otimes W\to W_2$$
are intertwiners. Within a single $V_i$, $\beta$ is the cross product and $\gamma$ vanishes. For distinct factors $\beta$ vanishes and $\gamma$ inserts the $2$ arguments into their respective positions. In particular $\gamma=0$ if $d=1$.

\medskip
\noindent\textit{A $4$-leg identity.} In the sign calculation $F(x\otimes y)=y\otimes x$ is the ordinary linear flip on $W\otimes W$. Let $E$ project orthogonally onto $\bigoplus_i V_i\otimes V_i$. Neither operator is yet known to intertwine. For an orthonormal real basis $(v_{ia})_{a=1}^7$ of $V_i$ put $\Omega_i=\sum_a v_{ia}\otimes v_{ia}$ and let $K_E$ act by $x\otimes y\to b(x,y)\Omega_i$ on $V_i\otimes V_i$ and by zero on $V_i\otimes V_j$ for $i\ne j$.

\begin{samepage}
\begin{lemma}\label{lem:four-legs}
The operator $S=2FE-E-K_E$ satisfies
$$S(U_W\boxtimes U_W)=(U_W\boxtimes U_W)S$$
for every unitary multiplicative matrix $U$ on $A_d$.
\end{lemma}
\end{samepage}

\begin{proof}
The scalar form
$$H(x,y,z,w)=b(\beta(x,y),\beta(z,w))$$
is an intertwiner by construction. Its cyclic rotation $H(y,z,w,x)$ is one as well. To check this using only ordered compositions, write $(v_a)$ for the combined real basis of $W$. The cup $1\to\sum_a v_a\otimes v_a$ is the adjoint of the cap $b$. Append that cup to the $4$ inputs $x,y,z,w$, apply $H$ to the $4$ middle legs, then apply $b$ to the outer legs. This gives $\sum_a b(x,v_a)H(y,z,w,v_a)=H(y,z,w,x)$. For their sum $J$ define $S'$ by
$$b^{\otimes2}\big(S'(x\otimes y), w\otimes z\big)=J(x,y,z,w)$$
This is an ordered composition too. Append $2$ nested cups $\sum_{a,c}v_a\otimes v_c\otimes v_c\otimes v_a$ to $x,y$ and apply $J$ to the first $4$ legs. The output is $\sum_{a,c} J(x,y,v_a,v_c)v_c\otimes v_a$, which is $S'(x\otimes y)$.

It remains to evaluate $J$. By multilinearity take each argument in a single block. Both terms vanish unless all $4$ arguments are in the same block. There define
$$\Psi(x,y,z,w)=H(x,y,z,w) -b(x,z)b(y,w)+b(x,w)b(y,z)$$
This form changes sign within each pair and is unchanged by exchanging the $2$ pairs. The cross product norm identity gives $\Psi(x,y,x,y)=0$. Polarizing in $y$ and using pair exchange yields $\Psi(x,y,x,w)=0$. Polarizing in $x$ now gives antisymmetry in slots one and $3$. The transpositions $(12),(13),(34)$ generate the symmetric group, so $\Psi$ is alternating. The cyclic rotation cancels it, giving
$$J(x,y,z,w)=2b(x,z)b(y,w)-b(x,w)b(y,z)-b(x,y)b(z,w)$$
Pairing with $w\otimes z$ in this order shows that $S'=2FE-E-K_E$.
\end{proof}

\begin{samepage}
\begin{proposition}\label{prop:recover}
The ordinary flip on $W\otimes W$ is an intertwiner. Explicitly, put
$$
p_\lambda(t)=\prod_{\substack{\mu\in\{0,1,-3,-6\}\\\mu\ne\lambda}}
                  \frac{t-\mu}{\lambda-\mu}
$$
Then
$$E=1-p_0(S),\qquad F= E-2p_{-3}(S)+\gamma^*\gamma-(1-E)$$
on the generating space $W\otimes W$.
\end{proposition}
\end{samepage}

\begin{proof}
On $V_i\otimes V_i$ split the symmetric tensors into their traceless part and the line of $\Omega_i$. Together with the alternating and mixed tensors this gives
$$\begin{array}{|c|cccc|}\hline
 &\operatorname{Sym}^2_0 V_i&\Lambda^2 V_i&\mathbb C\Omega_i&V_i\otimes V_j\ (i\ne j)\\ \hline
 E&1&1&1&0\\
 FE&1&-1&1&0\\
 K_E&0&0&7&0\\ \hline
 S&1&-3&-6&0\\ \hline
\end{array}$$
since $K_E$ acts by $7$ on the line and vanishes on the other spaces. Hence $1-p_0(S)=E$ and $FE=E-2p_{-3}(S)$. These polynomial identities hold even if the zero eigenspace is absent.

For each unordered pair $\{i,j\}$, $i\ne j$, the $2$ ordered input spaces map isometrically to the same subspace of $W_2$, with their identifications related by the ordinary flip. Different unordered pairs have orthogonal images. Thus $\gamma^*\gamma=(1-E)(1+F)$. This computation of a scalar operator does not require $F$ to be an intertwiner. Adding its mixed part to $FE$ gives the asserted flip polynomial. All terms on the right intertwine by Lemma~\ref{lem:four-legs} and the adjoint rule.
\end{proof}

At $d=2$ the calculation in \texttt{overlap\_and\_flip.py} checks the polynomial on the whole tensor square, including the products between the $2$ copies.

\section{Classical symmetry and mixed products}
\label{sec:classical}

\begin{samepage}
\begin{lemma}\label{lem:coefficients}
Let $v_{ij}$ be the coefficients of $U_W$. Then
$$C^*(1,U_{ia}:i,a)=C^*(1,v_{ij}:i,j),\qquad [v_{ij},v_{kl}]=0$$
so the restriction to $W$ generates the full commutative coefficient algebra.
\end{lemma}
\end{samepage}

\begin{proof}
Comparing row $(i,j)$ and column $(a,b')$ in the flip relation of Proposition~\ref{prop:recover} gives
$$\big(F(U_W\boxtimes U_W)\big)_{(i,j),(a,b')}=v_{ja}v_{ib'}=v_{ib'}v_{ja}$$
for all indices, the last product coming from $(U_W\boxtimes U_W)F$. These entries are self-adjoint by Lemma~\ref{lem:orthogonal-leg}, hence generate a commutative $C^*$-algebra.

For a basis vector $e_x$ with support $i_1<\ldots<i_k$, take its $k$ one-position basis vectors in this order and form their left-associated product. At each multiplication the old and new supports are disjoint. Consequently the product is $e_x$ with coefficient one. Iterating the multiplication relation with this parenthesization expresses every entry of the column of $U$ at $e_x$ as a scalar linear combination of words in the $v_{ij}$. The empty support is covered by invariance of $1$. Conversely the $v_{ij}$ are entries of $U$ in the chosen basis.
\end{proof}

We write $G_2$ for the compact group of real automorphisms of the division octonions. This realization can equivalently be defined by the orthogonal stabilizer of the cross product on the imaginary space. Indeed, a real automorphism fixes $1$. Each imaginary vector of positive norm has negative real square, and conversely a vector $a1+x$, with $a$ real and $x$ imaginary, can have negative real square only if $a=0$, as its imaginary part after squaring is $2ax$. Thus an automorphism preserves the imaginary space, its norm and the cross product. An orthogonal map preserving the cross product extends by the identity on the real line, since the scalar part of the product of imaginary vectors is the negative dot product.

\begin{samepage}
\begin{proposition}\label{prop:points}
The complex unitary automorphisms of the product are given by
$$\{U\in \mathrm U(8^d):m(U\otimes U)=Um\}=G_2^d\rtimes S_d$$
where $G_2^d$ acts by factor automorphisms and $S_d$ permutes the factors.
\end{proposition}
\end{samepage}

\begin{proof}
Specialize the preceding construction to scalar coefficients. On $W$ the matrix is real orthogonal, and its tensor square commutes with $E$. For $x=\sum_i x_i$ with $x_i\in V_i$, we have
$$E(x\otimes x)=x\otimes x\quad\Longleftrightarrow\quad x_i\otimes x_j=0\ (i\ne j)\quad\Longleftrightarrow\quad x\in\bigcup_i V_i$$
since the mixed components are mutually orthogonal. The image of $V_i$ lies in a single block. Indeed, if it met distinct blocks in vectors of positive norm, their sum would violate the same test. Each $V_i$ has dimension $7$, so its image is an entire block and invertibility makes the correspondence a permutation.

After undoing this permutation, the restrictions preserve the individual cross products by the intertwining property of $\beta$. They therefore give elements of $G_2$. Their componentwise action agrees with the given matrix on $W$ and on $1$, hence everywhere by the disjoint-support products in Lemma~\ref{lem:coefficients}. Conversely every such tensor product and every permutation of the factors is unitary and multiplicative on pure tensors, hence on the full space. The $2$ subgroups have trivial intersection, and the permutations act on the first subgroup by permuting its factors.
\end{proof}

We can now pass from scalar automorphisms to arbitrary operator coefficients.

\begin{samepage}
\begin{theorem}\label{rigid}
Let $d\ge1$ and let $U$ be unitary and multiplicative on $A_d$ over a $C^*$-algebra $B$. In a real orthonormal basis
$$U_{ia}^*=U_{ia},\qquad U_{ia}U_{jc}=U_{jc}U_{ia}$$
for all $i,j,a,c$. If $x$ is the coordinate matrix of $G=G_2^d\rtimes S_d$, there is a unique $*$-homomorphism
$$\pi:C(G)\to B,\qquad \pi(x_{ia})=U_{ia}$$
so the universal unitary quantum automorphism group is $G$ itself.
\end{theorem}
\end{samepage}

\begin{proof}
Let $C\subset B$ be the $C^*$-algebra generated by the entries of $U$. By Lemma~\ref{lem:coefficients} and the commutative Gelfand representation, $C=C(X)$ for its compact character space $X$. Evaluation at any character yields a matrix from Proposition~\ref{prop:points}. Writing $G=G_2^d\rtimes S_d$, we obtain
$$\varphi:X\to G,\qquad \varphi(\chi)=(\chi(U_{ia}))_{ia},\qquad \varphi^*(x_{ia})=U_{ia}$$
where $x_{ia}$ are the ordinary coordinate functions on $G$. The continuous map $\varphi$ is injective because the entries generate $C$. Consider its pullback $\varphi^*:C(G)\to C(X)$. It is onto $C$ and unique, since the coordinate functions and their conjugates separate points and generate the continuous functions on the compact group. When $U$ is a compact quantum group corepresentation this map respects coproducts, as is seen on each matrix coefficient from the corepresentation equation. In particular a faithful action has a classical compact subgroup as its acting quantum group. The full group acts by the matrices above and itself satisfies all the relations. This gives the universal assertion.
\end{proof}

The distinction between the internal and mixed parts of the product is visible on the first $2$ factors.

\begin{samepage}
\begin{corollary}\label{cor:boundary}
For $d\ge2$ put $m_{01}=(P_0+P_1)m|_{W\otimes W}$. There exist unitary compact quantum group corepresentations $U$ with
$$U1=1,\qquad UP_k=P_kU,\qquad m_{01}(U_W\boxtimes U_W)=Um_{01}$$
whose coefficients do not commute. Thus the flip argument needs the mixed product into $W_2$.
\end{corollary}
\end{samepage}

\begin{proof}
Let $s,t$ be the $2$ canonical generators of $\Gamma=(\mathbb Z_2)*(\mathbb Z_2)$, and work in the full group $C^*$-algebra with coproduct $g\to g\otimes g$ for $g\in\Gamma$. Choose a surjective linear functional $\ell:\mathbb F_2^3\to\mathbb F_2$. Take the diagonal matrix
$$U_{yx}=\delta_{yx}\,s^{\ell(x_1)}t^{\ell(x_2)}$$
with the factors in this order. This gives a unitary corepresentation fixing the unit and commuting with every $P_k$. On each individual block the coefficient is a character of its additive label group with values in a single cyclic subgroup of order at most $2$. Thus each same-block product is preserved, including its scalar part. The indicated projected product vanishes on every mixed block, so it is preserved there as well.

Choose a label with $\ell=1$ in each of the first $2$ blocks. In the order second then first, their product has coefficient $st$, whereas the product of their coefficients is $ts$. These are distinct group elements and are distinguished by the left regular representation. The coefficients generate the noncommutative group $C^*$-algebra, and the discrepancy is witnessed entirely in $W_2$.
\end{proof}

\section{The universal algebra between 2 twists}\label{sec:model}

Let $K=(\mathbb F_2^3)^d$, $N=\#K$ and $G=G_2^d\rtimes S_d$. Write $m(e_a,e_c)=\sigma(a,c)e_{a+c}$ and let $p,q:K\times K\to\mathbb T$ be normalized unitary $2$-cocycles. Thus $p(0,a)=p(a,0)=1$ and
$$p(a,c)p(a+c,t)=p(c,t)p(a,c+t)$$
We impose this identity on the extra phases only. The octonion signs $\sigma$ have the associator of Lemma~\ref{lem:oct-model} in each factor. Put $A^p=(A_d,m^p)$ with $m^p(e_a,e_c)=p(a,c)m(e_a,e_c)$, keeping the Hermitian metric fixed. A quantum isomorphism from $A^p$ to $A^q$ means a unitary matrix over a $C^*$-algebra $B$ satisfying
$$m^q(U\boxtimes U)=Um^p$$
For a cocycle $p$ write $\lambda_a^p\delta_c=p(a,c)\delta_{a+c}$ on $\ell^2(K)$. These unitaries satisfy $\lambda_a^p\lambda_c^p=p(a,c)\lambda_{a+c}^p$. Let $x_{ia}(g)$ be the real entries of $g\in G$ in the octonion basis.

\begin{samepage}
\begin{theorem}\label{thm:model}
The universal $C^*$-algebra for the two-sided multiplicativity relation is the concrete subalgebra
$$\mathcal B(p,q)=C^*(v_{ia}:i,a\in K)\subset C(G)\otimes M_N\otimes M_N, \qquad v_{ia}=x_{ia}\otimes\lambda_i^{\bar q}\otimes\lambda_a^p$$
Here $M_N=M_N(\mathbb C)$. In particular a finite matrix solution exists for every pair of twists.
\end{theorem}
\end{samepage}

\begin{proof}
The matrix $v$ is unitary because it is $x$ multiplied on the left and right by diagonal matrices of unitaries in the $2$ auxiliary legs. In row $k$ and column $(a,c)$ the factors $q(i,j)\overline{q(i,j)}$ cancel. We obtain
$$\sum_{i+j=k}\sigma(i,j)q(i,j)v_{ia}v_{jc}=\sigma(a,c)p(a,c)v_{k,a+c}$$
because after removing $p(a,c)$ and the common matrix legs $\lambda_k^{\bar q}\otimes\lambda_{a+c}^p$ we are left with multiplicativity of $x$. Evaluation at the identity of $G$ gives a finite matrix solution.

Conversely let $U$ satisfy the two-sided multiplicativity relation. The same computation in reverse shows that
$$Y_{ia}=U_{ia}\otimes\lambda_i^q\otimes\lambda_a^{\bar p}$$
is unitary and preserves $m$. Indeed the regular factors supply $q(i,j)$ on the left and cancel $p(a,c)$ on the right. Theorem~\ref{rigid} gives a $*$-homomorphism $\pi:C(G)\to B\otimes M_N\otimes M_N$ taking $x_{ia}$ to $Y_{ia}$. Apply $\pi\otimes\mathrm{id}\otimes\mathrm{id}$ to the displayed model and permute the scalar matrix legs. Its generators become
$$U_{ia}\otimes(\lambda_i^q\otimes\lambda_i^{\bar q}) \otimes(\lambda_a^{\bar p}\otimes\lambda_a^p)$$
For any unitary $R$ on $\mathbb C^N$, $R\otimes\bar R$ and its adjoint fix $\xi=N^{-1/2}\sum_t\delta_t\otimes\delta_t$. The projection onto $\mathbb C(\xi\otimes\xi)$ in the auxiliary space therefore commutes with all image generators and their adjoints. Compression to this corner is multiplicative on the image algebra. It defines a $*$-homomorphism into $B$ sending $v_{ia}$ to $U_{ia}$. Uniqueness follows from generation.
\end{proof}

\begin{samepage}
\begin{corollary}\label{cor:cqg}
For $p=q$ the model with coproduct
$$\Delta(v_{ia})=\sum_{k\in K}v_{ik}\otimes v_{ka}$$
is the universal compact matrix quantum group preserving the multiplication of $A^p$ by a unitary corepresentation.
\end{corollary}
\end{samepage}

\begin{proof}
Composition of $2$ solutions with commuting coefficient legs gives a solution by the two-sided multiplicativity relation. This defines the coproduct by universality and gives coassociativity on generators. We use the compact matrix quantum group convention of Woronowicz~\cite{Wo}. The entrywise adjoint matrix $\bar v=(v_{ia}^*)$ is also unitary, since the model again factors as a diagonal unitary, the real matrix $x$, and a diagonal unitary. Explicitly, on either the fundamental matrix or its entrywise adjoint, and on their ordered tensor products, the coefficients $u_{ij}$ satisfy
$$\sum_k\Delta(u_{ik})(1\otimes u_{jk}^*)=u_{ij}\otimes1,\qquad \sum_k (u_{ki}^*\otimes1)\Delta(u_{kj})=1\otimes u_{ij}$$
Their linear span is dense, which gives both cancellation conditions.
\end{proof}

\medskip
\noindent\textit{Signs and integration.} What replaces the Haar integral when the source and target are different? Each choice of the $2$ twists still gives an algebra of coefficients. Its invariant trace can be read off from ordinary integration on $G$.

Write $b_p$ for the alternating binary form given by
$$(-1)^{b_p(a,c)}=p(a,c)\overline{p(c,a)}$$
and similarly for $q$. Indeed, commuting a twisted basis unitary past a product of $2$ others shows that the commutation factor is multiplicative in each argument. Since $K$ has exponent $2$ it takes values in $\{\pm1\}$, and is $1$ on the diagonal.

For words $I=(i_1,\ldots,i_s)$ and $A=(a_1,\ldots,a_s)$ in $K$ put
$$|I|=\sum_j i_j,\qquad c_p(I)=\prod_{j=2}^s p(i_1+\ldots+i_{j-1},i_j),\qquad x_{IA}=\prod_{j=1}^s x_{i_ja_j}$$
with degree zero and phase one for the empty word. Use $v_{IA}$ for the corresponding ordered product of generators. By composing through a third multiplication $m^r$ we obtain
$$\Delta_r:\mathcal B(p,q)\to\mathcal B(r,q)\otimes\mathcal B(p,r),\qquad v_{ia}\to\sum_k v_{ik}\otimes v_{ka}$$
where each generator belongs to the algebra indicated by its leg. The cases $r=q,p$ give the left and right coactions. They commute by matrix multiplication, and the density conditions follow by the same unitary identities as in Corollary~\ref{cor:cqg}.

\begin{samepage}
\begin{theorem}\label{thm:trace}
The generators of $\mathcal B(p,q)$ satisfy
$$v_{ia}^*=q(i,i)\overline{p(a,a)}v_{ia},\qquad v_{ia}v_{jc}=(-1)^{b_q(i,j)+b_p(a,c)}v_{jc}v_{ia}$$
for all indices. The unique state invariant under the left coaction is the faithful trace
$$\tau_{p,q}(v_{IA})=\overline{c_q(I)}c_p(A)\int_G x_{IA}(g)\,dg$$
and this is also the unique state invariant under the right coaction.
\end{theorem}
\end{samepage}

\begin{proof}
The $x_{ia}$ are real and commute. The adjoint and commutation formulas follow from the multiplication rules of the $2$ regular representations in Theorem~\ref{thm:model}. In this model restrict the product of Haar integration on $G$ and the $2$ normalized matrix traces to $\mathcal B(p,q)$. This gives a faithful trace since Haar measure has full support. To compute it, write
$$v_{IA}=\overline{c_q(I)}c_p(A)\,x_{IA}\otimes\lambda_{|I|}^{\bar q}\otimes\lambda_{|A|}^p$$
where the $2$ matrix traces require $|I|=|A|=0$. The integral of $x_{IA}$ already imposes these conditions. Indeed every character $\chi$ of $K$ gives a diagonal automorphism $d_\chi e_a=\chi(a)e_a$ of the original product. Left and right translation by $d_\chi$ multiply the integrand by $\chi(|I|)$ and $\chi(|A|)$ respectively. This proves the moment formula.

For arbitrary $r$ the $2$ averaging identities are
$$
\begin{aligned}
(\tau_{r,q}\otimes\mathrm{id})\Delta_r(z)&=\tau_{p,q}(z)1\\
(\mathrm{id}\otimes\tau_{p,r})\Delta_r(z)&=\tau_{p,q}(z)1
\end{aligned}
$$
for $z\in\mathcal B(p,q)$. Indeed on the word $v_{IA}$ the first average contains the sum over intermediate words $J$. The phases $c_r(J)$ and $\overline{c_r(J)}$ cancel. Only terms with $|J|=0$ contribute, so the first matrix leg of the remaining model is the identity. Its scalar function, apart from the common phase, is
$$\sum_J\left(\int_G x_{IJ}(g)\,dg\right)x_{JA}(h)=\int_G x_{IA}(gh)\,dg=\int_G x_{IA}(g)\,dg$$
for every $h\in G$. This vanishes unless $|A|=0$, making the other matrix leg the identity as well. Left invariance of Haar measure gives the second calculation in the same way. The adjoint formula and density now give both identities on the whole algebra.

In particular $\tau_{q,q}$ is the Haar state. If $\sigma$ is invariant on the left, apply $\tau_{q,q}\otimes\sigma$ to $\Delta_q(z)$. Averaging in the first leg gives $\tau_{p,q}(z)$, and averaging in the second gives $\sigma(z)$. This proves uniqueness. Interchanging the legs gives uniqueness on the right.
\end{proof}

The $2$ coactions thus have a common invariant state, as in the study of ergodic coactions by Bichon, De Rijdt and Vaes~\cite{tnBDV}. A single coefficient already gives a familiar distribution.

\begin{samepage}
\begin{corollary}\label{cor:sphere}
At $d=1$, take $i,a\in K-\{0\}$ and choose $z\in\mathbb T$ with $z^2=q(i,i)\overline{p(a,a)}$. Then $zv_{ia}$ is self-adjoint and its law under $\tau_{p,q}$ is
$$\frac{15}{16}(1-t^2)^2\,dt\qquad(-1\le t\le1)$$
for every choice of the $2$ twists.
\end{corollary}
\end{samepage}

\begin{proof}
The adjoint formula gives self-adjointness, and $(zv_{ia})^2=x_{ia}^2\otimes1\otimes1$. The odd moments vanish by the degree condition. Thus all moments agree with those of $x_{ia}$ on $G_2$. The group acts transitively on the unit sphere of the imaginary octonions~\cite{Baez}, so $x_{ia}$ has the law of a coordinate of the uniform measure on $S^6$. Slicing the sphere gives the stated density.
\end{proof}

\section{All irreducible matrix sizes}\label{sec:matrix-sizes}

The concrete model determines the least possible size of a matrix solution of the quantum isomorphism relations. The answer is a finite calculation over the binary field. Moreover, no intermediate power of $2$ is missing from the irreducible sizes.

Write $L=\mathbb F_2^3$, so $K=L^d$, and set
$$\mathcal P=\mathrm{GL}(L)^d\rtimes S_d\subset\mathrm{GL}(K)$$
acting by changes of basis and permutations. With the forms of Theorem~\ref{thm:trace} we use $\rho^*b_q(a,c)=b_q(\rho a,\rho c)$.

\medskip
\noindent\textit{Evaluation and support.} Put $D=K\oplus K$ in row, column order, and set $\omega((i,a),(j,c))=\overline{q(i,j)}p(a,c)$. Use the twisted regular unitaries $u_{(i,a)}=\lambda_i^{\bar q}\otimes\lambda_a^p$. By Theorem~\ref{thm:model} the algebra under study is
$$\mathcal B=C^*(x_{ia}\otimes u_{(i,a)}:i,a\in K) \ \subset\ C(G)\otimes C^*_\omega[D]$$
At each $g\in G$ form the linear subspace
$$H_g=\operatorname{span}_{\mathbb F_2} \{(i,a):x_{ia}(g)\ne0\}\subset D$$
Write $b_D=b_q\oplus b_p$. For related descriptions of representations by orbits in graded twists see Bichon, Neshveyev and Yamashita~\cite{BNY}. Here the row and column cocycles can differ.

\begin{samepage}
\begin{lemma}\label{lem:size-evaluation}
Every irreducible representation of $\mathcal B$ factors through evaluation at some $g\in G$. We have
$$\operatorname{ev}_g(\mathcal B)=C^*_{\omega|_{H_g}}[H_g],\qquad \dim\pi=2^{\operatorname{rank}(b_D|_{H_g})/2}$$
for every irreducible representation $\pi$ of this image algebra.
\end{lemma}
\end{samepage}

\begin{proof}
For $\chi\in\widehat K$ the diagonal map $d_\chi e_a=\chi(a)e_a$ is a unitary automorphism of $A_d$ by the grading, hence belongs to $G$. Let $\widehat D$ act on $G$ by $g\to d_\chi g d_\eta$ for $(\chi,\eta)\in\widehat D$. Under this action $x_{ia}$ transforms by the character $(i,a)$. We claim that $C(G/\widehat D)\otimes 1$ is contained in $\mathcal B$. Indeed the real coordinate functions generate a dense polynomial algebra on $G$. Averaging such polynomials over $\widehat D$ retains precisely the monomials of total degree zero in $D$. Each retained monomial tensored with $1$ is a scalar multiple of the corresponding product of generators of $\mathcal B$, since the twisted unitaries multiply up to phases. Averaging is continuous, proving the claim.

This central subalgebra acts by a character in any irreducible representation. Let the corresponding orbit be that of $g$. If $a\in\mathcal B$ vanishes at $g$, it vanishes on the whole orbit, because replacing $g$ by $d_\chi g d_\eta$ applies the automorphism $u_{(i,c)}\to\chi(i)\eta(c)u_{(i,c)}$ to its value. For any $\varepsilon>0$, choose an invariant neighborhood of that orbit on which $\|a\|<\varepsilon$ pointwise. There is a continuous invariant function $f$ with values in $[0,1]$, zero on the orbit and one off the neighborhood, by separation of closed sets on the compact Hausdorff quotient. Thus $\|a-fa\|\le\varepsilon$ and $fa$ acts by zero. This proves the factorization.

Evaluation gives exactly the algebra spanned by $u_h$ for $h\in H_g$, since we can divide by the scalar coefficients on the support. These unitaries are linearly independent by applying them to the delta vector at zero. The center is the span of those indexed by the radical $R$ of $b_D|_{H_g}$, as is seen by conjugating by each basis unitary. Taking representatives of $H_g/R$ gives a free basis over the center. By the structure theorem for finite-dimensional $C^*$-algebras, each minimal central projection cuts out a full matrix algebra. Its size satisfies
$$(\dim\pi)^2=\#(H_g/R)=2^{\operatorname{rank}(b_D|_{H_g})}$$
by the free basis calculation. Taking square roots proves the formula. Conversely every such matrix block yields an irreducible representation by evaluation.
\end{proof}

The distinction between a permutation of the grading group and its lift to the algebra matters for this calculation.

\begin{samepage}
\begin{lemma}\label{lem:signed-lift}
For each $\rho\in\mathcal P$ there is a lift $g_\rho\in G$ with
$$g_\rho e_a=\varepsilon_a e_{\rho a},\qquad \varepsilon_a\in\{-1,1\}$$
for every $a\in K$.
\end{lemma}
\end{samepage}

\begin{proof}
It suffices to treat $M\in\mathrm{GL}(L)$ on one factor. Let $f$ be the binary exponent of Lemma~\ref{lem:oct-model}. The function $c(a,b')=f(Ma,Mb')+f(a,b')$ is a normalized binary $2$-cocycle, since the determinants in the $2$ associator exponents agree. Its diagonal is zero because every nonidentity basis vector squares to $-1$. Hence the group on $\mathbb F_2\times L$ with law
$$(s,a)(t,b')=(s+t+c(a,b'),a+b')$$
has exponent $2$, so is an elementary abelian group. Projection to $L$ has a linear section $a\to(h(a),a)$ in these vector-space structures. Thus $c(a,b')=h(a)+h(b')+h(a+b')$, which proves that $e_a\to(-1)^{h(a)}e_{Ma}$ is multiplicative. Tensoring and permuting factors gives the assertion.
\end{proof}

\begin{samepage}
\begin{lemma}\label{lem:graph-enlarge}
Every $H_g$ contains a graph $\Gamma_\rho=\{(\rho a,a):a\in K\}$ for some $\rho\in\mathcal P$. Conversely each such graph is the first member of a chain
$$\Gamma_\rho=H^{(0)}\subset H^{(1)}\subset\ldots \subset H^{(3d)}=D$$
of successive codimension-one inclusions in which every member is $H_g$ for some $g\in G$.
\end{lemma}
\end{samepage}

\begin{proof}
Undo the factor permutation of $g$. The tensor product formula for matrix coefficients shows that $H_g$ is then the direct sum of the one-factor relations in $L\oplus L$. Indeed the coefficient on zero indices is one in every factor, so each supported pair in one factor also occurs with all other indices zero. Each relation projects onto both copies of $L$ by invertibility of the matrix. For a relation $H$ put $R_1=\{x:(x,0)\in H\}$ and $R_2=\{y:(0,y)\in H\}$. It induces an isomorphism $L/R_2\to L/R_1$ taking $y+R_2$ to $x+R_1$ whenever $(x,y)\in H$. Choose complements of the kernels and lift this isomorphism between the complements. Extend it by any isomorphism $R_2\to R_1$, possible since their dimensions agree. The resulting invertible map has graph in $H$. Restoring the factor permutation gives the first assertion.

To realize the chain, choose a basis $w_1,\ldots,w_{3d}$ of $K$ made of single-factor labels. For each basis label $w$ there is a smooth curve $R_w(t)$ in $G$ starting at the identity, with matrix entries supported on shifts $0,w$ and with a derivative different from zero in at least one entry of shift $w$. Here the shift of row $i$ and column $a$ means $i+a$. For the label of the quaternion unit $i$ in one factor, use the Cayley-Dickson coordinates of Lemma~\ref{lem:oct-model} and put
$$(a,b')\to (a,(\cos t+i\sin t)b')$$
Substitution in the doubled product proves multiplicativity, since $\overline{u t'}\,u b'=\bar t' b'$ for a unit quaternion $u$ and $t',b'\in\mathbb H$. The map is orthogonal and its derivative on the second component is left multiplication by $i$. Conjugate by a signed lift from Lemma~\ref{lem:signed-lift} to obtain any other label in $L-\{0\}$ in that factor, and act trivially on the remaining factors.

Let $J_j$ be the span of the first $j$ basis labels. In the product $R_{w_1}(t)\ldots R_{w_j}(t)$ all shifts belong to $J_j$ and every diagonal entry is close to $1$ for small $t$. The derivative at zero is the sum of the individual derivatives. Its support meets every shift $w_k$ with $k\le j$, since these shifts are distinct. For $0<|t|$ small enough the support of the product therefore meets every one of them. Multiplying this product on the right by $g_\rho$ gives a matrix whose support span is exactly
$$H^{(j)}=\Gamma_\rho+(J_j\oplus\{0\})$$
Indeed the diagonal entries before multiplication supply the graph, and subtracting graph elements from the selected pairs supplies every $(w_k,0)$. The sum is direct, proving the chain assertion.
\end{proof}

The graph of a minimizing alignment and the full support give the endpoints of the size interval.

\begin{samepage}
\begin{theorem}\label{thm:sizes}
Define
$$r_{\min}=\frac12\min_{\rho\in\mathcal P} \operatorname{rank}_{\mathbb F_2}(b_p+\rho^* b_q), \qquad r_{\max}=\frac12\big(\operatorname{rank}_{\mathbb F_2}b_p +\operatorname{rank}_{\mathbb F_2}b_q\big)$$
All irreducible representations of the universal algebra of Theorem~\ref{thm:model} are finite dimensional. Their set of dimensions is exactly
$$\{2^j:r_{\min}\leq j\leq r_{\max},\ j\in\mathbb Z\}$$
In particular the least size of a matrix realization is $2^{r_{\min}}$. A scalar unitary isomorphism exists if and only if $b_p$ and $b_q$ belong to the same $\mathcal P$-orbit.
\end{theorem}
\end{samepage}

\begin{proof}
Restriction of $b_D$ to $\Gamma_\rho$ gives $b_p+\rho^*b_q$ in the column coordinates. Rank cannot increase on restriction, so Lemmas~\ref{lem:size-evaluation} and~\ref{lem:graph-enlarge} bound all dimensions by the stated endpoints. Start the chain at a minimizing graph. Each step adds one row and one column to a matrix of the alternating form. Writing $r_j=\operatorname{rank}(b_D|_{H^{(j)}})$ gives
$$r_0=2r_{\min},\qquad r_{j+1}-r_j\in\{0,2\},\qquad r_{3d}=2r_{\max}$$
since splitting off nondegenerate planes proves that alternating forms have even rank also in characteristic $2$. The last rank is that of $b_D$. Hence every intermediate exponent is attained. Any finite-dimensional representation is a direct sum of irreducibles, so the least size is the lower endpoint. A scalar representation is equivalent to the defining relations being satisfied by a scalar unitary, giving the last assertion.
\end{proof}

\begin{samepage}
\begin{remark}
For $d=1$ there are only $2$ orbits of binary alternating forms, of ranks $0$ and $2$. The irreducible sizes are
$$\begin{array}{|c|ccc|}\hline
 (\operatorname{rank}b_p,\operatorname{rank}b_q)&(0,0)&(0,2)\text{ or }(2,0)&(2,2)\\ \hline
 \text{Sizes}&1&2&1,2,4\\ \hline
\end{array}$$
since all rank-$2$ alternating forms in dimension $3$ are equivalent by a change of basis.
\end{remark}
\end{samepage}

\medskip
\noindent\textit{Prescribed signs on the coefficient space.} The size theorem has a relative version in which row and column signs are implemented on the same auxiliary space as the solution. Such signs arise from the $2$ nuclei when the associator has a radical. More generally, take a binary space $T$ and a linear map $\lambda:T\to D^*$, with $D=K\oplus K$ as above. Adjoin to the solution an ordinary unitary representation $t\to R_t$ of $T$ satisfying
$$R_t v_{ia}R_t^*=(-1)^{\lambda(t)(i,a)}v_{ia}$$
For $H\subset D$ let $u(H)$ be half the rank on $H\oplus T$ of
$$\Omega((x,t),(y,w))=b_D(x,y)+\lambda(t)(y)+\lambda(w)(x)$$
The representation of $T$ need not be faithful.

\begin{samepage}
\begin{theorem}\label{relative}
The joint irreducible sizes of the solutions with these prescribed signs are exactly
$$\{2^j:\min_{\rho\in\mathcal P}u(\Gamma_\rho)\le j\le u(D)\}$$
All finite sizes are the positive multiples of the least one. For every subspace $H$ we have
$$u(H)=\dim H-\dim H_0+\frac12\operatorname{rank}(b_D|_{H_0})$$
where $H_0=H\cap\bigcap_t\ker\lambda(t)$.
\end{theorem}
\end{samepage}

\begin{proof}
Conjugation by each $R_t$ fixes the central orbit functions in Lemma~\ref{lem:size-evaluation}, by the degree-zero monomial argument. Hence they act by a character in a joint irreducible representation. The same vanishing argument as in that lemma reduces the original coefficients to evaluation at some $g$. Their image before imposing any further quotient is the twisted group algebra of $H_g$. The action on its degree-$x$ unitaries is multiplication by $(-1)^{\lambda(t)(x)}$, since those unitaries are products of supported generators up to scalars.

The resulting joint representation factors through the twisted group algebra on $H_g\oplus T$ with cocycle
$$((x,t),(y,w))\to \omega(x,y)(-1)^{\lambda(t)(y)}$$
Conversely the unitaries in this algebra at $(x,0)$ and $(0,t)$ realize the evaluated coefficients and the prescribed signs, respectively. They generate it, so every irreducible representation of this finite algebra occurs. Its commutation form is $\Omega$. The center computation of Lemma~\ref{lem:size-evaluation} gives the dimension $2^{u(H_g)}$. By Lemma~\ref{lem:graph-enlarge} each support contains a graph, and from a minimizing graph the chain of supports still increases the rank by at most $2$ per step after adjoining the fixed $T$. This proves the interval. Direct sums yield precisely the stated multiples.

For the last formula put $k=\dim H-\dim H_0$. Pair a complement of $H_0$ with $k$ dual vectors of $T$. They span a nondegenerate space of dimension $2k$. Orthogonalizing $H_0$ against this space adds only $T$-vectors to its elements, preserving its restricted form. The remaining directions in $T$ are radical, giving
$$\operatorname{rank}\big(\Omega|_{H\oplus T}\big)=2k+\operatorname{rank}(b_D|_{H_0})$$
as required for $2u(H)$.
\end{proof}

At $d=1$ take $q=1$ and $b_p$ of rank $2$. Prescribe a column sign given by a linear functional taking the value $1$ on a generator of $\operatorname{rad} b_p$. On every graph its kernel is a plane on which $b_p$ has rank $2$. The least size increases from $2$ to $4$. A surjective functional vanishing on the radical leaves the minimum at $2$.

The binary enumeration in \texttt{orbits.py} gives finite examples for the support calculations.

\medskip
\noindent\textit{Where the sizes occur.} The upper endpoint in Theorem~\ref{thm:sizes} is the size seen by the invariant trace. To see this, consider the matrix of a typical element of $G$. On each of the $d$ imaginary spaces it has a block of size $7$ going to the corresponding space under the permutation of the factors. Almost surely all $49$ entries of each such block are different from zero.

\begin{samepage}
\begin{theorem}\label{thm:generic}
For Haar almost every $g\in G$ we have $H_g=D$. In the representation associated to the trace $\tau_{p,q}$ of Theorem~\ref{thm:trace} we have
$$\mathcal B(p,q)''\simeq L^\infty[0,1]\,\bar{\otimes}\, M_{2^{r_{\max}}}(\mathbb C)$$
with the integral of the normalized matrix trace. In particular at $q=p$ with $\operatorname{rank}b_p=2r$ the matrix size is $4^r$.
\end{theorem}
\end{samepage}

\begin{proof}
On each permutation component the entries in question are real analytic functions on the connected group $G_2^d$. Each takes the value $1$ or $-1$ somewhere by Lemma~\ref{lem:signed-lift}, so its zero set has Haar measure zero. For each pair of corresponding positions the support thus contains all $(i,a)$ with $i,a\in L-\{0\}$. By adding pairs with a common coordinate we obtain all $(i,0)$ and $(0,a)$ in these positions. Together these span $D$.

Let $\widehat D$ act on $G$ as in Lemma~\ref{lem:size-evaluation} and on $C^*_\omega[D]$ by $u_h\to\overline{\chi(h)}u_h$ for $\chi\in\widehat D$. Then
$$\mathcal B(p,q)=\big(C(G)\otimes C^*_\omega[D]\big)^{\widehat D}$$
since averaging a coordinate monomial tensored with $u_h$ retains it precisely when the monomial has degree $h$. In that case the tensor is a scalar multiple of a product of the $v_{ia}$. These monomials suffice by density.

The same averaging gives the fixed algebra in the weak closure for the product trace. A character fixing $g$ is trivial on $H_g$, so the action on $G$ is free almost everywhere. Choose a measurable set $Y$ meeting each free orbit once, for instance by taking the first matrix in lexicographic order. Restriction to $Y$ gives
$$\mathcal B(p,q)''\simeq L^\infty(Y)\,\bar{\otimes}\,C^*_\omega[D]$$
with the image of Haar measure on $Y$, since a matrix function on $Y$ extends uniquely by equivariance up to null sets. By Lemma~\ref{lem:size-evaluation} the finite algebra is a direct sum of matrix blocks of size $2^{r_{\max}}$. With the weights of these blocks the corresponding copies of $Y$ form a standard probability space without atoms, giving the asserted trace model.
\end{proof}

\medskip
\noindent\textit{The classical subgroup.} At the other end of the interval, a representation of size $1$ simply replaces the entries $v_{ia}$ by numbers. We first describe the subgroups obtained by allowing only certain shifts $i+a$ in an octonion matrix. Write $T^2=\mathbb T^2$.

\begin{samepage}
\begin{lemma}\label{lem:tower}
For $J\subset L$ a linear subspace put $G_J=\{g\in G_2:x_{ia}(g)=0\text{ for }i+a\notin J\}$. We have
$$\begin{array}{|c|cccc|}\hline
\dim J&0&1&2&3\\ \hline
G_J&\mathbb Z_2^3&T^2\rtimes\mathbb Z_2&SO(4)&G_2\\
\dim G_J&0&2&6&14\\ \hline
\end{array}$$
where $\mathbb Z_2$ acts on $T^2$ by inversion.
\end{lemma}
\end{samepage}

\begin{proof}
The shift condition means that $g$ commutes with the signs $d_\chi$ for all $\chi$ trivial on $J$. At $J=0$ we obtain the diagonal automorphisms, precisely the signs themselves. At $J=L$ we have the full group.

Take $J=\{0,w\}$. An element of $G_J$ fixes $1$ and sends $e_w$ to $\pm e_w$. In the stabilizer of $e_w$ use left multiplication by $e_w$ as complex structure on $\{1,e_w\}^\perp$. Its $3$ coordinate lines are the planes corresponding to the other cosets of $J$. Choose $a,b$ so that $w,a,b$ form a basis of $L$, and use $e_a,e_b,e_ae_b$ as complex unit vectors on these lines. For $z,t\in\mathbb C$ the multiplication table gives
$$(ze_a)(te_b)=\overline{zt}(e_ae_b)$$
by the associator sign in Lemma~\ref{lem:oct-model}. Thus the diagonal phases have product $1$, giving the diagonal torus of $SU(3)$. Indeed the first $2$ phases can be chosen freely, since $e_w,ze_a,te_b$ for $|z|=|t|=1$ form a basic triple in the sense of Baez~\cite{Baez}. Such a triple determines an automorphism taking $e_w,e_a,e_b$ to it. A sign $d_\chi$ with $\chi(w)=-1$ acts by complex conjugation up to signs on the lines and inverts the torus.

For $\dim J=2$ use a signed lift to take $J$ to the quaternion grades. The condition means preservation of $\mathbb H$ and its orthogonal complement. In the doubled coordinates the maps
$$(a,b)\to (ua\bar u,vb\bar u),\qquad |u|=|v|=1$$
are automorphisms by direct multiplication. Every automorphism of $\mathbb H$ is conjugation by a unit quaternion, and the image of $(0,1)$ then determines the extension. These maps give all of $G_J$ with kernel $\{(1,1),(-1,-1)\}$, the usual presentation of $SO(4)$.
\end{proof}

Write $L_k\subset K$ for the labels in position $k$. The characters of $\mathcal B(p,p)$ form the group $G_p^{\rm class}$ of scalar unitary automorphisms of $A^p$. It is the largest classical subgroup of the quantum automorphism group by universality.

\begin{samepage}
\begin{theorem}\label{thm:classical}
The dimension of the classical subgroup is
$$\dim G_p^{\rm class}=\sum_{k=1}^d\delta\big(\dim(L_k\cap\operatorname{rad} b_p)\big),\qquad \delta(j)=2^{j+1}-2$$
so only the intersections of the radical with the individual factors enter the formula.
\end{theorem}
\end{samepage}

\begin{proof}
By Lemma~\ref{lem:graph-enlarge} we can write $H_g=\Gamma_\rho+(J\oplus\{0\})$ with $\rho\in\mathcal P$. Here $J$ is the direct sum of its intersections with the $L_k$, by the decomposition into individual factors in that proof. The form $b_D$ vanishes on $H_g$ precisely when
$$\rho^*b_p=b_p,\qquad J\subset\operatorname{rad}b_p$$
by pairing graph vectors first with each other and then with $(j,0)$ for $j\in J$.

Put $J_k=L_k\cap\operatorname{rad}b_p$ and $J_*=\bigoplus_k J_k$. For each $\rho$ preserving $b_p$ consider the product translate
$$\left(\prod_{k=1}^d G_{J_k}\right)g_\rho$$
with the signed lift of Lemma~\ref{lem:signed-lift}. Its matrices have support in $H=\Gamma_\rho+(J_*\oplus\{0\})$, and every $g$ giving a character belongs to such a translate by undoing its permutation and signed lift.

The twisted algebra of $H$ is commutative. Each of its characters multiplies the supported entries of $g$ by fixed phases, giving a scalar solution. This accounts for all characters over $g$ since every character of the subalgebra for $H_g\subset H$ extends to the finite commutative algebra for $H$. Thus the classical group is a finite union of copies of these translates obtained by multiplying matrix entries by phases. All have the same dimension, which Lemma~\ref{lem:tower} computes as stated.
\end{proof}

At $d=1$ the forms of rank $2$ give a single twist up to isomorphism by Theorem~\ref{thm:sizes}, since an isomorphism of products transports the automorphism group. Denote this twist by $G_2^{-1}$.

\begin{samepage}
\begin{theorem}\label{thm:g2strata}
Suppose $d=1$ and $\operatorname{rad}b_p=\{0,r\}$. Let $T^2$ be the identity component of $G_{\{0,r\}}$ and $t_1,t_2,t_3$ its elements of order $2$. Put
$$N_T=N_{G_2}(T^2),\qquad Z=\bigcup_{i,j=1}^3\{g\in G_2:gt_jg^{-1}=t_i\}$$
so $N_T\subset Z$. The irreducible representations of $C(G_2^{-1})$ over $g$ have sizes given by
$$\begin{array}{|c|ccc|}\hline
\text{Location of }g&N_T&Z-N_T&G_2-Z\\ \hline
\text{Size}&1&2&4\\
\text{Dimension of the locus}&2&6&14\\ \hline
\end{array}$$
where $Z$ is a union of $9$ translates of $SO(4)$.
\end{theorem}
\end{samepage}

\begin{proof}
The signs $d_\chi$ with $\chi(r)=1$ are exactly the $4$ elements of $T^2$ squaring to the identity, by its diagonal description. Their common centralizer has identity component $T^2$ by Lemma~\ref{lem:tower}. Thus permuting the $3$ involutions is equivalent to normalizing $T^2$. The involutions are conjugate by signed lifts and each has centralizer $G_{\ker\chi}\simeq SO(4)$, proving the assertion on translates.

Project $H_g$ onto $P\oplus P$ with $P=L/\langle r\rangle$, and call the image $H'$. The form $b_D$ descends to a symplectic form there. Both projections of $H'$ onto $P$ are onto. A linear relation on $H'$ is given by a pair of characters $\chi,\eta$ of $P$ with
$$\chi(i)=\eta(a)\quad\text{whenever }x_{ia}(g)\ne0$$
which says exactly that $gd_\eta g^{-1}=d_\chi$. For a relation other than the identity both characters differ from $1$. Thus $H'$ has dimension below $4$ precisely on $Z$. It has dimension $2$ precisely when all $3$ involutions are permuted, since then the relations form a space of dimension $2$.

In dimension $2$ the image is the graph of an isomorphism of binary planes. Every such isomorphism preserves the symplectic form, so the restricted rank is zero. In dimensions $3$ and $4$ the ranks are $2$ and $4$, respectively. Lemma~\ref{lem:size-evaluation} gives the sizes. The normalizer acts by permutations of the involutions with kernel their common centralizer, hence has dimension $2$. Removing it from the translates leaves dimension $6$, and the complement of the translates is open of dimension $14$.
\end{proof}

The program \texttt{strata.py} checks the dimensions of the shift groups on the Lie algebra and compares the rank and sign tests on the binary supports.

\section{Associative factors}
\label{rg:sec}

A quaternion factor changes the answer qualitatively. Equip $M_s=M_s(\mathbb C)$ with the normalized trace metric $\langle x,y\rangle=s^{-1}\operatorname{Tr}(y^*x)$. The complexification of $\mathbb H$ with its basis metric is $M_2$ with this metric. Indeed the matrices
$$\begin{pmatrix}i&0\\0&-i\end{pmatrix},\qquad \begin{pmatrix}0&1\\-1&0\end{pmatrix}$$
satisfy the quaternion relations, and together with their product and the identity form an orthonormal basis. Consequently $h$ quaternion factors give $M_{2^h}$. The next construction also covers arbitrary matrix sizes and direct sums.

\medskip
\noindent\textit{An intrinsic associative factor.} Let $D$ be a finite-dimensional complex $C^*$-algebra with the tracial state $\tau(x)=\operatorname{Tr}(L_x)/\dim D$, where $L$ denotes its left regular representation. Give $D$ the scalar product $\langle x,y\rangle=\tau(y^*x)$. For the extra phases $p,q$ of Section~\ref{sec:model} consider the unitary multiplicativity problem from $D\otimes A^p$ to $D\otimes A^q$, with no requirement imposed on either tensor factor. The target coefficient algebra is a $C^*$-algebra $B$. Write $N=8^d$, $d\ge1$.

\begin{samepage}
\begin{lemma}\label{rg:intrinsic}
Every solution restricts to a unitary multiplicative matrix on $D\otimes1$. The associated map $\alpha:D\to D\otimes B$ is a $*$-homomorphism satisfying
$$\alpha(1)=1,\qquad (\tau\otimes\mathrm{id})\alpha(x)=\tau(x)1_B$$
for every $x\in D$.
\end{lemma}
\end{samepage}

\begin{proof}
For $D=\bigoplus_j M_{s_j}$ write $l=\dim D=\sum_j s_j^2$. The matrix units of the $j$-th block have squared norm $s_j/l$. On replacing them by orthonormal units, each product of matching matrix units has coefficient $\sqrt{l/s_j}$ and each output has $s_j$ ordered preimages. Thus $m_Dm_D^*=lI$. By associativity the overlap of its bracketings is $l^2I$.

The cocycle identity says that both bracketings on each homogeneous triple in $A^p$ acquire precisely the same unit phase. It cancels in the overlap. Thus the overlap for the whole product is
$$l^2 I_D\otimes T=l^2\,64^d\sum_{k=0}^d4^{-k}(I_D\otimes P_k)$$
by Proposition~\ref{prop:overlap}. This computation only reorganizes the scalar spaces for evaluating the operator. The equation intertwining the overlaps follows by composing the original ordered intertwiners with their adjoints. The top eigenspace on either side is $D\otimes 1$.

The restriction fixes the unit, since its multiplicativity makes left multiplication by the image of $1$ fix every column of a unitary matrix. It preserves $\tau$ since $\tau(x)=\langle x,1\rangle$. In an orthonormal basis of self-adjoint elements the bilinear form $\tau(xy)$ has identity matrix. Multiplicativity and trace preservation give $P^tP=I$ for the restricted unitary $P$, hence $P^t=P^*$ and its entries are self-adjoint. This proves preservation of the involution.
\end{proof}

\begin{samepage}
\begin{theorem}[Factorization of the unitary equations]\label{rg:factor}
Solutions are in bijection with pairs of $*$-homomorphisms
$$\alpha:D\to D\otimes B,\qquad \rho:\mathcal B(p,q)\to D\otimes B$$
with $\alpha(1)=\rho(1)=1$ and commuting ranges, where $\alpha$ preserves $\tau$ and has a unitary coefficient matrix on $D$. In terms of the generators in Theorem~\ref{thm:model}, the correspondence is
$$x\otimes e_a\to \sum_i\big(\rho(v_{ia})\alpha(x)\big)\otimes e_i$$
The displayed order groups the scalar $D$ and coefficient $B$ legs together. We keep the coefficient products in the indicated order.
\end{theorem}
\end{samepage}

\begin{proof}
After restricting by Lemma~\ref{rg:intrinsic}, write $Y_{ia}\in D\otimes B$ for the coefficients of the image of $1\otimes e_a$. Commutativity of $x\otimes1$ with $1\otimes e_a$ shows that each $Y_{ia}$ commutes with $\alpha(D)$, and multiplying the $2$ images gives the coefficient formula with $Y_{ia}$ in place of $\rho(v_{ia})$. The original matrix is the product of the matrix $(L\otimes\mathrm{id})(Y)$ and a copy of $P$ on each grade. Both the original matrix and the copies of $P$ are unitary. The left regular representation $L$ is a faithful $*$-representation on the trace Hilbert space. Hence $Y$ is a unitary matrix over $D\otimes B$. Multiplication of $2$ inputs with $D$-coordinate $1$ gives
$$m^q(Y\boxtimes Y)=Ym^p,\qquad \rho(v_{ia})=Y_{ia}$$
where the first equality ensures that the second defines $\rho$ by universality. Taking adjoints preserves commutation with the $*$-closed range of $\alpha$. Conversely the same factorization proves unitarity. Commuting the middle coefficients belonging to the $2$ ranges gives multiplicativity on pure tensors, hence on all inputs. The restrictions recover both maps since $v_{i0}=\mathbf 1_{i=0}1$.
\end{proof}

For $D=\mathbb C^l$ the restricted matrix is a magic unitary $P$, as in Wang's quantum permutation group~\cite{Wang}. Indeed its rows consist of orthogonal projections summing to one, and trace preservation gives column sums one, hence column orthogonality as well. The second map gives $l$ arbitrary copies of $\mathcal B(p,q)$, the $j$-th commuting with the $j$-th row of $P$. Thus for $p=q$ one obtains the free wreath product by $S_l^+$ in the row presentation of Bichon~\cite{BichonFree}. For general $D$ the commuting-range description is related to the free wreath constructions of Fima and Pittau~\cite{rgFP} and of Fima and Troupel~\cite{rgFT}. The intrinsic recovery of $D$ here uses the nonassociative product, and the $2$ source and target twists may differ.

\medskip
\noindent\textit{A concrete universal model for matrix factors.} Let $C(U_s^+)$ denote the universal $C^*$-algebra generated by a matrix $Q=(Q_{ij})$ for which both $Q$ and the entrywise adjoint $\bar Q=(Q_{ij}^*)$ are unitary. We use the full free product, denoted by $*_{\mathbb C}$.

\begin{samepage}
\begin{theorem}\label{rg:sandwich}
For $D=M_s$ the universal coefficient algebra of the amplified problem is the subalgebra of $C(U_s^+)*_{\mathbb C}\mathcal B(p,q)$ generated by
$$w_{i a}^{\,jk,uv}= Q_{ju}\, v_{ia}\, Q_{kv}^* \qquad (1\le j,k,u,v\le s,\ i,a\in K)$$
These are its entries from $\sqrt{s}E_{uv}\otimes e_a$ to $\sqrt{s}E_{jk}\otimes e_i$. For $p=q$ the model carries the universal compact matrix quantum group structure.
\end{theorem}
\end{samepage}

\begin{proof}
Take the conjugate maps
$$\alpha(x)=Q(x\otimes1)Q^*,\qquad \rho(z)=Q(I_s\otimes z)Q^*$$
whose ranges commute. The coefficient matrix of $\alpha$ is the ordered product $Q\boxtimes\bar Q$, which is unitary and fixes the vector of the identity. Hence it preserves the trace, and Theorem~\ref{rg:factor} yields the asserted solution.

For any solution, faithfully represent its coefficient algebra on a Hilbert space $\mathcal H$. The matrix units $\alpha(E_{uv})$ on $\mathbb C^s\otimes\mathcal H$ have equivalent diagonal ranges whose orthogonal sum is the whole space. Each range has dimension $\dim\mathcal H$, also for infinite dimension. Choose a unitary from $\mathcal H$ onto the first range and transport it to the other ranges by $\alpha(E_{u1})$. These columns form a unitary $Q$ with $\alpha(x)=Q(x\otimes1)Q^*$. The restriction matrix is $Q\boxtimes\bar Q$. Its unitarity, after removing the first unitary leg, implies that $\bar Q$ is unitary as well.

Now $Q^*\rho(z)Q$ lies in the commutant of the scalar matrix units, so it is $I_s\otimes\pi(z)$ for a $*$-representation $\pi$. The free product universal property gives the desired representation on the displayed subalgebra. Its generators have exactly the prescribed entries, so its range lies in the original coefficient algebra, regardless of the enlargement used to choose $Q$. Uniqueness holds on generators. When $p=q$, the free product coproduct restricts to the matrix coproduct on $w$, as follows by expanding the $3$ factors in order. Both $w$ and its entrywise adjoint are unitary by ordered leg factorization, with the outer legs exchanged for the latter. The cancellation argument of Corollary~\ref{cor:cqg} applies.
\end{proof}

For instance, taking $Q$ diagonal with entries $R_1,\ldots,R_s$ gives a particularly simple action on the matrix units. The image of $E_{jk}\otimes e_a$ is
$$\sum_i E_{jk}\otimes e_i\otimes R_j v_{ia}R_k^*$$
for arbitrary unitary coefficients $R_j$. On multiplying the images of $E_{jk}\otimes e_a$ and $E_{kl}\otimes e_c$, the adjacent $R_k^*R_k$ cancel. The matrix model is tested on explicit products by \texttt{rigid\_amplification.py}.

\section{The finite spectrum after amplification}

\begin{samepage}
\begin{theorem}\label{rg:sizes}
Take $D=M_s$ with $s\ge2$, $d\ge1$ and put $k=2^{r_{\min}}$ as in Theorem~\ref{thm:sizes}. The finite dimensions of irreducible representations of the amplified universal algebra are exactly
$$k,2k,3k,\ldots$$
In particular, adding even one quaternion factor to an untwisted octonion tensor power gives a quantum automorphism algebra admitting every positive finite irreducible dimension. The same conclusion holds for any self-twist $p=q$.
\end{theorem}
\end{samepage}

\begin{proof}
In a representation on $\mathbb C^b$ the construction of $Q$ in Theorem~\ref{rg:sandwich} takes place over $M_b$. It recovers a representation of $\mathcal B(p,q)$ on the same $\mathbb C^b$. Theorem~\ref{thm:sizes} therefore gives $k\mid b$.

Conversely take $Q=\operatorname{diag}(1,S,1,\ldots,1)$ for an arbitrary unitary $S$ on $\mathbb C^b$. Its entrywise adjoint is unitary. For any representation $\pi$ of $\mathcal B(p,q)$ on $\mathbb C^b$, the generated algebra contains $\pi(\mathcal B(p,q))$ by using the $(1,1)$ matrix unit on both sides, and it contains $S$ by taking the $(2,1)$ unit on both sides and $v_{00}=1$. It thus suffices to generate $M_b$ from $\pi(\mathcal B(p,q))$ and $S$.

If $k\ge2$ and $b=kt$, amplify a representation of minimum dimension by $I_t$, giving the algebra $M_k\otimes I_t$. Take
$$S=\operatorname{diag}(U,V,I_t,\ldots,I_t)$$
where $U$ is a diagonal unitary with distinct eigenvalues and $V$ a cyclic shift on $\mathbb C^t$. Any element of the commutant is $I_k\otimes R$ with $R$ commuting with both of these unitaries, hence scalar.

If $k=1$, take a scalar solution and postcompose it with a diagonal sign character other than the identity character of the grading $K$. This gives $2$ distinct characters, since the scalar solution is invertible. For $b>1$ let the first act on the line of the constant vector and the second on its orthogonal complement. The image contains the projection onto that line. Choose $S$ diagonal with distinct eigenvalues in the standard basis. A diagonal matrix commuting with the constant projection is scalar. The case $b=1$ is immediate. In all cases the finite-dimensional double commutant theorem gives $M_b$.
\end{proof}

\begin{samepage}
\begin{corollary}[Finite associative factors]\label{rg:all}
For any $D$ as above with $\dim D>1$, the amplified universal algebra has a finite irreducible representation of dimension $b$ precisely when
$$b=kt,\qquad k=2^{r_{\min}},\qquad t\in\{1,2,3,\ldots\}$$
with the same minimum as for $M_s$ in Theorem~\ref{rg:sizes}.
\end{corollary}
\end{samepage}

\begin{proof}
The universal algebra exists by the unitary equations, which admit solutions with $\alpha(x)=x\otimes1$ and $\rho(z)=1\otimes\pi(z)$. For a representation in $M_b$ write $D=\bigoplus_j M_{s_j}$ and project $\alpha$ to its $j$-th target summand. On $\mathbb C^{s_jb}$ the $i$-th domain block has multiplicity $t_{ji}$, so $s_j b=\sum_i s_i t_{ji}$. In the commutant, each multiplicity space of positive dimension carries a representation of $\mathcal B(p,q)$ via $\rho$. Thus $k$ divides every $t_{ji}$. Taking $g=\gcd_i s_i$, we have
$$gk\mid\sum_i s_i t_{ji}=s_j b\qquad\text{for all }j$$
and taking the gcd over $j$ gives $k\mid b$.

Suppose $b=kt$. If $D$ contains a matrix summand of size at least $2$, use the irreducible construction of Theorem~\ref{rg:sizes} on that summand. On each other summand take the identity action and the same unamplified representation on $\mathbb C^b$. The range of the full solution contains $M_b$ from the chosen summand. For $D=\mathbb C^l$, $l\ge2$, take $\alpha$ trivial. It suffices to choose $2$ representations of $\mathcal B(p,q)$ together generating $M_b$, since the copies in the remaining coordinates may be repeats.

When $k\ge2$, let one image be $M_k\otimes I_t$ and the second its conjugate by a unitary $\Theta$. On the first $2$ $t$-blocks set
$$
\Theta=\frac1{\sqrt2}
 \begin{pmatrix}UV&U\\ V&-I_t\end{pmatrix}
$$
and use the identity on all other blocks. Here $U$ is a diagonal unitary with distinct eigenvalues and $V$ a cyclic shift. Unitarity follows by factoring out $\operatorname{diag}(U,I_t)$ on the left and $\operatorname{diag}(V,I_t)$ on the right. If $(I_k\otimes X)\Theta=\Theta(I_k\otimes Y)$, the lower right block of the displayed matrix forces $X=Y$. The other $2$ off-diagonal blocks imply $X$ commutes with $U,V$, hence is scalar.

For $k=1$, all $N$ sign characters acting on one scalar solution give distinct characters. In particular there are at least $3$, so the algebra maps onto $\mathbb C^3$. Use the permutation involutions $P=(1\,2)(3\,4)\ldots$ and $Q=(2\,3)(4\,5)\ldots$ on $b$ letters, omitting incomplete pairs. For the first copy use the $2$ spectral projections of $P$, allowing zero projections. For the second copy use those of $Q$, splitting off the first coordinate projection $E_{11}$ in its positive space. The $2$ images together contain $P,Q,E_{11}$. The permutations act transitively, so left and right translates of $E_{11}$ give every matrix unit. This also handles $b=1$.
\end{proof}

\begin{samepage}
\begin{remark}\label{rg:scope}
The factorization and the matrix model extend to any pair of finite-dimensional Hilbert space algebras whose identities have norm one, whenever the unitary multiplicativity equations admit a solution and the kernels of
$$(m_L-m_R)(m_L-m_R)^*$$
are both exactly the respective unit lines. Indeed on tensoring with $D$ the displayed operator becomes $l^2I_D$ tensored with the original operator. Thus its kernel identifies the associative factor, and the remaining proof is unchanged. The universal coefficient algebra of the initial pair exists by taking the universal unitary matrix subject to the product relations, since its generators are norm bounded by one. Every solution fixes the unit by the column argument of Lemma~\ref{rg:intrinsic}. Compact quantum group conclusions in this generality require a separate check on the entrywise adjoint.

In particular, consider binary sign products with common alternating trilinear associator $A$ on a binary space of size $N$. At a grade $x$, the overlap eigenvalue is $N^2 2^{-\operatorname{rank}A(x,-,-)}$ by summing the character in the second variable. Both individual bracketings times their adjoints equal $N^2 I$, so the kernel above is the span of the grades in the radical. A zero radical suffices. The common associator makes the difference of the sign exponents a $2$-cocycle, and its twisted regular unitaries give a diagonal matrix solution. This proves the same factorization for a family beyond sums of $3$-dimensional volume blocks.
\end{remark}
\end{samepage}

\section{Examples and ribbon graphs}\label{sec:examples}

We first compare commutativity of the coefficient algebra with existence of a scalar solution.

\begin{samepage}
\begin{corollary}
The coefficient algebra satisfies
$$\mathcal B(p,q)\ \text{commutative}\quad\Longleftrightarrow\quad b_p=b_q=0$$
For a single product $A^p$ with $\operatorname{rank} b_p=2r$, its quantum automorphism algebra has irreducible dimensions $2^j$ for $j=0,1,\ldots,2r$.
\end{corollary}
\end{samepage}

\begin{proof}
For the first claim, when both forms vanish all the twisted unitaries in each auxiliary leg commute, as do the real coordinates. Otherwise the upper endpoint in Theorem~\ref{thm:sizes} gives an irreducible representation of dimension at least $2$. For $p=q$ take $\rho=1$ to attain the lower endpoint.
\end{proof}

\medskip
\noindent\textit{A pair requiring $2\times 2$ matrices.} Take $d=1$, $p=1$, and $q(a,c)=(-1)^{a_1c_2}$. Set
$$X=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad Z=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\qquad D_a=Z^{a_2}X^{a_1}$$
Since $XZ=-ZX$, the rule $D_aD_c=q(a,c)D_{a+c}$ makes $U_{ia}=\mathbf 1_{i=a}D_a$ a unitary solution of the two-sided multiplicativity relation. Theorem~\ref{thm:sizes} gives minimum size $2$.

There is even an obstruction to a nonunitary scalar algebra isomorphism. The untwisted octonions are alternative. For $u=(a,b)$, $v=(c,t)$ in the doubling formula, put $s=a+\bar a\in\mathbb R$. Then $u^2=(a^2-|b|^2,sb)$, and both $u(uv)$ and $u^2v$ equal
$$\big((a^2-|b|^2)c-s\bar t b,\ t(a^2-|b|^2)+sb\bar c\big)$$
Conjugation gives right alternativity, and both identities extend by complexification. In the twisted algebra let $u,v,w$ be the $3$ basis units indexed by the $3$ independent coordinate vectors. The twist makes $u,v$ commute while their associator sign with $w$ remains $-1$ by the cocycle identity. Thus the additive associators satisfy
$$[u,v,w]=[v,u,w]=2(uv)w\ne0$$
which contradicts the polarization of left alternativity. Yet the unitary solution above transports all planar contractions.

The same example can be read on a torus. For a normalized binary sign factor the multiplication defines a cyclic tensor by pairing the output with a third variable by the coefficient of the unit in the product. A ribbon graph contracts these tensors using the inverse pairing along the edges. Call $2$ products spherically equivalent when all their connected planar contractions agree. We keep the binary dimension fixed and work on the signed algebra itself, the odd sector of the loop algebra. We take binary exponents $f$ with alternating trilinear coboundary, as for the octonion products. On the span of any $2$ grades the coboundary vanishes, so the basis product there is associative. Writing $P(a)=f(a,a)$, squaring the product of $2$ basis elements gives $P(a+b)+P(a)+P(b)=f(a,b)+f(b,a)$.

\begin{samepage}
\begin{corollary}
There is a planar expression $S$ for the flip on $A_d\otimes A_d$ with the following property. For any signed algebra $A'$ spherically equivalent to $A_d$, write $F'$ for its flip and $S'$ for the evaluation of $S$ on $A'$. Then
$$A'\simeq A_d\quad\Longleftrightarrow\quad \operatorname{Tr}((F')^*S')=8^{2d}$$
where the left side denotes complex algebra isomorphism and the trace is a single linear combination of contractions of genus at most $1$.
\end{corollary}
\end{samepage}

\begin{proof}
Write $N=8^d$. We first express adjoints, the unit and the full flip on the source by planar operations. In the orthonormal basis $v_a=\mathrm i^{P(a)}e_a$ the bilinear pairing is the dot product, with cup $\Omega=\sum_a v_a\otimes v_a$. The product has coefficient
$$g(a,b)=(-1)^{f(a,b)}\mathrm i^{P(a)+P(b)-P(a+b)}$$
at $v_{a+b}$. The polar identity gives $g(b,a)=\overline{g(a,b)}$ and the triple tensor is cyclic by associativity on the plane of its grades. Hence
$$m^*=(1\otimes m)(\Omega\otimes 1),\qquad v_0=N^{-1}m\Omega$$
where $1$ in a tensor of maps denotes the identity map. Indeed $g(a,a+b)=g(b,a)$ and $g(a,a)=1$. Thus adjoints and the unit require no crossing. This also proves that a unitary multiplicative matrix between these algebras preserves every closed planar evaluation. It fixes the unit, since left multiplication by its image fixes all columns of the unitary. Therefore it preserves the cap $v_0^*m$, its adjoint, and all their ordered compositions. This applies in particular to the diagonal solution above.

On the source, the $P_k$ are planar by Proposition~\ref{prop:overlap}. The real bilinear metric on $W$ is the negative of the product cap there. Lemma~\ref{lem:four-legs} and Proposition~\ref{prop:recover} thus express the flip on $W\otimes W$ by planar operations. For $k\ge1$ let $R_k$ be the left-associated product of $k$ copies of $W$, projected onto $W_k$, and put $R_0(1)=1$. View the maps as zero on the orthogonal complements of the indicated input spaces. Then $R_kR_k^*=k!P_k$, since only distinct factors survive and every output basis vector has $k!$ such ordered preimages. Let $B_{kj}$ exchange the groups of $k$ and $j$ generating legs by successive adjacent flips on $W$. It follows that
$$S=\sum_{k,j=0}^d \frac{1}{k!j!}(R_j\otimes R_k)B_{kj}(R_k^*\otimes R_j^*)$$
is a planar expression for the full flip $F$.

Evaluate this same expression on the target, obtaining $S'$. The spherical contractions include all closed planar expressions by the cup identities, with a circle worth $N$. In particular $\|S'\|_{\rm HS}^2=N^2$. The identity
$$\|S'-F'\|_{\rm HS}^2=2N^2-2\operatorname{Re}\operatorname{Tr}((F')^*S')$$
shows that $\operatorname{Tr}((F')^*S')=N^2$ holds exactly when $S'=F'$. This trace requires only one crossing, removable by a handle. Any disconnected factors besides the crossing component are spherical with fixed values. If the crossing is between separate components, they are each spherical. Thus the test is a linear combination of contractions of genus at most one, with constant terms absorbed by a circle.

If the test holds, replacing every crossing by $S$ on the source and $S'$ on the target gives equality of all closed tensor contractions. To see that this implies a scalar isomorphism, regard the real and imaginary parts of the cyclic tensor as a pair of real tensors. Conjugation reverses the first $2$ slots, so all pairwise index contractions of copies of these tensors agree. These contractions determine their joint orthogonal orbit. Indeed, average any polynomial on the pair over an orthogonal matrix with uniformly distributed orthonormal rows. Integrate the last row first, then proceed backwards. Given the preceding rows, each row is uniform on the unit sphere of their orthogonal complement. Its odd moments vanish, and its even moments are sums over pairings of entries of the complementary projection, times a constant depending only on the dimension and order. Indeed if $P$ projects onto this complement and $u$ is its uniform unit vector, rotational invariance gives
$$E(\langle u,x\rangle^{2k})=c_{k,\operatorname{rank}P}\,\langle Px,x\rangle^k$$
for real $x$. Polarization gives the asserted pairing expansion. Expanding the projection as the identity minus the preceding row projections proves the assertion about averages by induction. Distinct compact orbits are separated by such averages, by polynomial approximation of a continuous separating function on their union. An orthogonal identification of the tensors preserves the product by nondegeneracy of the dot product. Conversely any complex algebra isomorphism preserves the unit coefficient, which is the normalized trace of left multiplication by the grading, and hence preserves all the contractions.
\end{proof}

In the example with $d=1$ the sign cocycle leaves all spherical values unchanged, but alternativity rules out a scalar isomorphism. The corollary therefore forces a difference in genus $1$.

\medskip
\noindent\textit{Equal ranks can still require $4\times4$ matrices.} In $2$ factors, use dual coordinates $e^1,\ldots,e^6$ split into triples. Choose
$$b_p=e^1\wedge e^2,\qquad b_q=(e^1+e^4)\wedge(e^2+e^5)$$
A wedge $u\wedge v$ is realized by $(-1)^{u(a)v(c)}$. Although both forms have rank $2$, the image of every $\rho^* b_q$ projects injectively onto its image in each block, whereas the image of $b_p$ is supported in the first. The $4$ defining covectors are independent, so their sum of wedges has rank $4$. Both endpoints yield size $4$.

\medskip
\noindent\textit{Exact enumeration for $2$ factors.} In \texttt{orbits.py} we encode a binary alternating matrix by its strict upper triangle. There are $2^{15}$ masks. Starting with an unvisited mask, repeatedly apply all elementary additions within each triple by congruence and swap the triples. These generate the required group since binary elementary additions also generate the transpositions. Mark the resulting orbit and repeat. For each ordered pair of orbits, fix one representative in the first and minimize the rank of its binary sum with every element of the second. Invariance under simultaneous congruence justifies fixing the first representative. Elimination over $\mathbb F_2$ gives the following reproducible counts.
$$
\begin{array}{|l|rrrr|}\hline
\text{Rank}&0&2&4&6\\
\text{Forms}&1&651&18228&13888\\
\text{Orbits}&1&4&10&5\\
\hline
\text{Minimum matrix size}&1&2&4&8\\
\text{Ordered orbit pairs}&20&258&110&12\\ \hline
\end{array}
$$
The $20$ diagonal pairs admit scalar solutions. Of the other $380$, $12$ require size $8$.

\section{Transport and Haar moments}

Let $d\ge1$, $K=\mathbb F_2^{3d}$, $G=G_2^d\rtimes S_d$ with the compact real form of $G_2$. Let $p$ be any normalized circle-valued $2$-cocycle on $K$. Take the automorphism case $q=p$. Write $X$ for the ordinary $G$ representation on the complexified tensor algebra in the real octonion basis and $v$ for the twisted corepresentation
$$v_{ia}=x_{ia}\otimes\lambda_i^{\bar p}\otimes\lambda_a^p$$
Both preserve the support-one space $W$ of dimension $7d$. In what follows one may work on the full space or on $W$.

With the word notation of Section~\ref{sec:model} put
$$c(I)=c_p(I),\qquad D_s e_I=c(I)e_I$$
for each word of length $s$, including the empty word.

\begin{samepage}
\begin{theorem}[Transport]
The twisted and classical intertwiner spaces satisfy
$$\operatorname{Hom}(v^{\otimes r},v^{\otimes s}) =D_s^*\operatorname{Hom}_G(X^{\otimes r},X^{\otimes s})D_r$$
for all integers $r,s\ge 0$.
\end{theorem}
\end{samepage}

\begin{proof} Every sign character of $K$ acts diagonally on the basis by a multiplicative orthogonal map for either multiplication. For $X$ these are elements of $G$, and for $v$ they give scalar representations by universality. Hence either kind of intertwiner $S$ has entries zero unless the $2$ total degrees agree. In the concrete model
$$(v^{\otimes r})_{I,A} =\overline{c(I)}c(A)\, x_{IA}\otimes \lambda_{|I|}^{\bar p}\otimes\lambda_{|A|}^p , \qquad x_{IA}=\prod_{j=1}^r x_{i_j,a_j}$$
For any degree-preserving $S$, the matrix legs factor out of both sides of $Sv^{\otimes r}=v^{\otimes s}S$ entrywise, with the same unitary factors. Canceling them gives exactly the classical intertwiner equation for $D_s S D_r^*$. This proves both directions. For concatenated words,
$$c(IJ)=c(I)c(J)p(|I|,|J|)$$
by associativity of projective translations. Consequently the phase transport respects tensor products as well as composition and adjoints, since intertwiners preserve degrees.
\end{proof}

This reduces any diagrammatic presentation to a classical presentation. It does not itself give a finite list of defining relations.

\medskip
\noindent\textit{Integration.} The orthogonal projection onto invariant vectors is central to the integration formulas of Collins and \'Sniady~\cite{CD} for classical matrix groups and to their quantum counterparts in \cite{BC}. Here we can obtain this projection directly from the untwisted one.

For $r$ tensor powers the Haar average of the matrix is the orthogonal projection onto invariant vectors. Indeed invariance gives a projection with that range, acting identically on fixed vectors, and it is contractive by unitarity and positivity of Haar. Taking the tensor unit as source and $r$ copies as target in the preceding transport formula, the twisted projection is $D_r^* P_r^G D_r$, with $P_r^G$ the classical one. Thus all ordered coefficient moments are
$$h(v_{i_1a_1}\ldots v_{i_ra_r}) =\overline{c(I)}c(A)\int_G x_{IA}(g)\,dg$$
Adjoints can be eliminated using $v_{ia}^*=p(i,i)\overline{p(a,a)}v_{ia}$, since $X$ is real and $K$ has exponent $2$.

The diagonal coefficients are self-adjoint. We can therefore ask for the ordinary distribution of any partial sum of them. For $0\le t\le1$ let $I_t$ index the support-one basis vectors in the first $m=[td]$ positions and put
$$\chi_{d,t}=\sum_{i\in I_t}v_{ii},\qquad \chi_W=\chi_{d,1}$$
so $\chi_W$ is the generating character on $W$. Write $\mu$ for the law of the fundamental $7$-dimensional character $\chi_7$ of $G_2$ and $a_j=\int_{G_2}\chi_7^j$. We use the falling factorial $(m)_k=m(m-1)\ldots(m-k+1)$, with $(m)_0=1$.

\begin{samepage}
\begin{theorem}\label{thm:poisson}
For every twist $p$, the truncated and full characters have moments
$$
\begin{aligned}
h(\chi_{d,t}^r)&=\sum_{\substack{\pi\in\mathcal P(r)\\\#\pi\le m}}\frac{(m)_{\#\pi}}{(d)_{\#\pi}}\prod_{B\in\pi}a_{\#B}\\
h(\chi_W^r)&=\sum_{\substack{\pi\in\mathcal P(r)\\\#\pi\le d}}\prod_{B\in\pi}a_{\#B}
\end{aligned}
$$
where $\mathcal P(r)$ consists of all partitions of the $r$ positions. As $d\to\infty$ the law of $\chi_{d,t}$ converges to the compound Poisson law of intensity $t$ with jump distribution $\mu$.
\end{theorem}
\end{samepage}

\begin{proof}
In each diagonal word the row and column phases cancel, so we can work with Haar measure on $G$. Choose a uniform permutation of the $d$ factors and independent Haar elements of $G_2$ in these factors. Only fixed positions contribute to the trace. Consequently the variable has the same law as
$$\sum_{\substack{1\le j\le m\\ \sigma(j)=j}}\chi_7(g_j)$$
where $\sigma$ is the permutation and $g_j$ are the group elements.

In the $r$-th power, group the summands according to which positions coincide. For a partition with $k$ blocks there are $(m)_k$ injections of its blocks into the first $m$ positions. The permutation fixes all $k$ images with probability $(d-k)!/d!$. Each block of size $j$ contributes the moment $a_j$, independently of the others. This proves both formulas, including the empty moment.

For fixed $k$ the weight tends to $t^k$. Thus
$$\lim_{d\to\infty}h(\chi_{d,t}^r)=\sum_{\pi\in\mathcal P(r)}\prod_{B\in\pi}t a_{\#B}$$
and the classical cumulants are $ta_r$. These are the cumulants of a sum of independent variables of law $\mu$, with an independent Poisson number of terms of mean $t$. The jumps have absolute value at most $7$, so the limiting law has exponential moments and is determined by its moments.
\end{proof}

There is an exact answer to how many moments of the full character have already reached the limit. Write $M_r$ for the moment of order $r$ of the limiting law at $t=1$.

\begin{samepage}
\begin{corollary}\label{cor:cutoff}
For every $d\ge1$ we have
$$h(\chi_W^r)=M_r\quad(0\le r\le 2d+1),\qquad M_{2d+2}-h(\chi_W^{2d+2})=(2d+1)!!$$
so the first discrepancy counts the pairings of $2d+2$ points.
\end{corollary}
\end{samepage}

\begin{proof}
By transitivity on the sphere and irreducibility of the fundamental representation we have $a_1=0$ and $a_2=1$. Any partition with more than $d$ blocks needs at least $2d+2$ points to avoid singletons. At equality the omitted terms are precisely the pairings, each with weight one. Pairing the first available point in succession gives $(2d+1)(2d-1)\ldots 1$ choices.
\end{proof}

At $d=2$ and $r>0$ the formula gives $\frac12\sum_{j=0}^r\binom rj a_j a_{r-j}$. The dimensions $a_j$ of the $G_2$ invariant spaces satisfy the recurrence of Bostan, Tirrell, Westbury and Zhang~\cite{G2Moments}. Substituting their first $10$ values from \cite{G2Oct} gives
$$1,0,1,1,7,20,105,470,2555,14092$$
for orders $0$ through $9$. All $20$ twist classes of Section~\ref{sec:examples} share these moments. At order $6$ the difference from the limit is $120-105=15$, the number of pairings of $6$ points. Individual coefficient moments can retain phases, and for different products the integration formula is the invariant trace of Theorem~\ref{thm:trace}.

\medskip
\noindent\textit{The free law.} Instead of taking many octonion factors, take just one and tensor it with the algebra of functions on $l$ points. The resulting symmetry has the same jumps, with a different rule for combining them.

\begin{samepage}
\begin{theorem}\label{thm:free}
Take $d=1$, $p=q$ and $D=\mathbb C^l$ with $l\ge4$. For the character $\chi$ on $D\otimes W$ of the quantum automorphism group of $D\otimes A^p$ we have
$$h(\chi^r)=\sum_{\pi\in NC(r)}\prod_{B\in\pi}a_{\#B}$$
where $NC(r)$ is the set of noncrossing partitions. Thus $\chi$ has the free compound Poisson law of intensity $1$ with jump distribution $\mu$.
\end{theorem}
\end{samepage}

\begin{proof}
By Theorem~\ref{rg:factor} the group is the free wreath product of the quantum automorphism group of $A^p$ by $S_l^+$. In the row presentation the entries on $D\otimes W$ are $v_{ia}^{(j)}P_{jk}$, with $P$ the magic unitary and $v^{(j)}$ the $j$-th copy of the action on $W$. This is precisely the induced representation in the free wreath product theorem of Lemeux and Tarrago~\cite{LT}. The original Haar state is a trace by Theorem~\ref{thm:trace}, so their Kac type hypothesis holds. The theorem gives one factor per block of a noncrossing partition, equal to the corresponding moment of the original character. At $d=1$ these moments are $a_j$ by Theorem~\ref{thm:poisson}. Thus the free cumulants are $a_j$, giving the stated law.
\end{proof}

The classical limit at $t=1$ and the free law correspond under the Bercovici-Pata bijection~\cite{BP}. The first difference occurs at order $4$, where the crossing pairing contributes only to the classical sum. Here are the first moments.
$$
\begin{array}{|l|rrrrrrrr|}\hline
r&0&1&2&3&4&5&6&7\\ \hline
G_2&1&0&1&1&4&10&35&120\\
\text{Classical limit}&1&0&1&1&7&20&120&575\\
\text{Free law}&1&0&1&1&6&15&67&239\\ \hline
\end{array}
$$
The program \texttt{compound\_poisson.py} computes the $2$ partition sums from the first row.

\section{A basis of diagrams}

Continue with the hypotheses of the Haar calculation. Put $U=\mathbb C^7$ with its standard compact $G_2$ action, and identify $W=\bigoplus_{i=1}^d U_i$. For each $j$ fix any basis $\mathcal B_j$ of $\operatorname{Inv}_{G_2}(U^{\otimes j})$. One may use Kuperberg's fundamental-strand webs~\cite{Kup}, specialized to the classical group. For the graphical description by cross products see also Benkart and Elduque~\cite{BE}.

\begin{samepage}
\begin{proposition}
Bend the $r$ inputs by the invariant bilinear form. Take a partition $\pi$ of the $r+s$ legs into at most $d$ nonempty blocks and a tensor $T_B\in\mathcal B_{\#B}$ for each $B\in\pi$. Let $\iota_j:U\to W$ insert $U$ in position $j$. The tensors
$$\sum_{\substack{\phi:\pi\to\{1,\ldots,d\}\\ \phi\ {\rm injective}}}\ \bigotimes_{B\in\pi}\iota_{\phi(B)}^{\otimes\#B} T_B$$
form a basis of the classical invariant space, with the legs of each factor placed in the positions of $B$ in increasing order. Unbending gives a basis of the classical intertwiners $S:W^{\otimes r}\to W^{\otimes s}$. The maps $D_s^* S D_r$ give the twisted basis.
\end{proposition}
\end{samepage}

\begin{proof} The decomposition by position words in $W^{\otimes(r+s)}$ is a direct sum of $G_2^d$-modules. In a given word the product group acts independently on its fibers. Its fixed space is therefore the tensor product of the fiber invariant spaces, by independent Haar averaging. The permutation group orbits of words are exactly the stated equality patterns. The stabilizer of a word permutes only unused positions, acting identically on the indicated fiber. For a fixed partition $\pi$ the invariant space contributed by this orbit is therefore isomorphic to
$$\bigotimes_{B\in\pi}\operatorname{Inv}_{G_2}(U^{\otimes\#B})$$
since a single component determines all the others by transport. This proves spanning and independence, including the vacuum. The cocycle transport above proves the last assertion.
\end{proof}
\medskip
\noindent\textit{Composition.} To compose $2$ classical basis maps, enumerate partial matchings between blocks of the first and second map. A matching specifies exactly which blocks carry the same position. Every glued pair of legs must belong to matched blocks. Discard inconsistent matchings and those using more than $d$ distinct positions. Contract the decorating tensors at the glued legs and expand the surviving tensors in the chosen bases. Fully closed tensors contribute scalars. With $k$ distinct surviving positions and $\ell$ distinct positions disappearing into closed components, multiply by
$$\frac{(d-k)!}{(d-k-\ell)!}$$
which counts the extensions of each fixed injection of the surviving labels to the disappearing labels. Summing the results accounts for each pair of assignments exactly once. Tensor products use the same matching rule without glued legs. Conjugation transports both rules unchanged.

In the classical model let $E_{ij}$ be the same-position projection $E$ from Section~\ref{sec:flip}, moved to legs $i,j$ by flips. The projection
$$\prod_{\substack{i<j\\i\sim_\pi j}}E_{ij}\ \prod_{\substack{i<j\\i\not\sim_\pi j}}(1-E_{ij})$$
selects the exact equality pattern $\pi$, where $i\sim_\pi j$ means that the legs lie in the same block. Thus diagonal copies of one-block metric and cross-product webs, together with the flip and $E$, generate the basis. More explicitly, after discarding closed scalar components in a one-block web, each connected component has a boundary leg. The blockwise version forces its labels equal along all internal edges. The boundary projections then force the required coincidences and differences among components. The classical fundamental trivalent invariant is a scalar multiple of the cross-product form, with scalar fixed by the web normalization. Under twisting the transported flip generally carries phases. This gives complete multiplication rules in a diagram basis but leaves a minimal finite local presentation as a separate problem.

\section{Which products have classical symmetry?}\label{sec:finite}

Theorem~\ref{rigid} gives classical symmetry for all tensor powers of the octonions. Which other binary sign products have this property? Let $V=\mathbb F_2^n$, and let $f:V\times V\to\mathbb F_2$ be normalized, with alternating trilinear coboundary $A$. We write $E_f$ for the algebra with orthonormal basis $(e_x)_{x\in V}$ and product $e_xe_y=(-1)^{f(x,y)}e_{x+y}$, and put
$$C_f(x,y)=f(x,y)+f(y,x),\qquad \operatorname{Aut}(A)=\{\rho\in\mathrm{GL}(V):A(\rho x,\rho y,\rho z)=A(x,y,z)\}$$
where the last equality holds for all $x,y,z$. With $P(x)=f(x,x)$ we have
$$
\begin{aligned}
 P(x+y)+P(x)+P(y)&=C_f(x,y)\\
 C_f(x+y,z)+C_f(x,z)+C_f(y,z)&=A(x,y,z)
\end{aligned}
$$
by the calculation in Section~\ref{sec:examples} and by adding the coboundary equations in the orders $xyz,xzy,zxy$. Thus $C_f$ and $A$ are the second and third polars of $P$. The third differences of $P$ are constant, so its multilinear expression has degree at most $3$.

For a fixed $A$ the possible $C_f$ differ by arbitrary alternating bilinear forms. Indeed any such difference is obtained by adding a strictly upper triangular bilinear factor to $f$. If the commutators agree, the difference of the exponents is a symmetric cocycle. Its sign is a circle-valued coboundary, since in the associated abelian extension we can rescale the lifts of a binary basis to have square one. The resulting change of phases gives a unitary isomorphism.

We say that $E_f$ has \emph{classical symmetry} when every unitary multiplicative matrix on it has commuting entries.

\begin{samepage}
\begin{theorem}[A necessary condition]\label{prop:test}
If $E_f$ has classical symmetry then
$$C_f(\rho x,\rho y)=C_f(x,y)\qquad(x,y\in V)$$
for any $\rho\in\operatorname{Aut}(A)$.
\end{theorem}
\end{samepage}

\begin{proof}
Put $F(x,y)=f(\rho x,\rho y)+f(x,y)$. The coboundary of $F$ vanishes, so the matrices $D_x\delta_y=(-1)^{F(x,y)}\delta_{x+y}$ satisfy $D_xD_y=(-1)^{F(x,y)}D_{x+y}$. Consider the unitary matrix $U_{zx}=\delta_{z,\rho x}D_x$. We have
$$m(U\boxtimes U)(e_x\otimes e_y)=(-1)^{f(\rho x,\rho y)+F(x,y)}e_{\rho(x+y)}\otimes D_{x+y}=Um(e_x\otimes e_y)$$
so $U$ is multiplicative. Its entries commute only if $F$ is symmetric, which is the above formula.
\end{proof}

\medskip
\noindent\textit{The finite test.} A trilinear form is reduced if its radical is zero. In a binary basis $u_1,\ldots,u_n$, put
$$P_0(x)=\sum_{i<j<k} A(u_i,u_j,u_k)x_ix_jx_k,\qquad C_0(x,y)=P_0(x+y)+P_0(x)+P_0(y)$$
so $P_0$ has third polar $A$. Every possible commutator is $C_0+b$ with $b$ alternating bilinear. For a given automorphism $\rho$ the equations to be solved are
$$b(\rho u_i,\rho u_j)+b(u_i,u_j)=C_0(\rho u_i,\rho u_j)+C_0(u_i,u_j)\qquad(i<j)$$
in the $\binom n2$ upper triangular entries of $b$. Testing basis pairs suffices since the right hand side is bilinear in the pair, by invariance of $A$.

\begin{samepage}
\begin{lemma}\label{lem:certificate}
The numbers of reduced forms, up to linear equivalence, and of forms admitting an invariant commutator are
$$
\begin{array}{|l|rrrrrr|}\hline
n&3&4&5&6&7&8\\ \hline
\text{Reduced}&1&0&1&3&6&20\\
\text{Excluded by the equations}&0&0&1&2&6&17\\
\text{Admitting a solution}&1&0&0&1&0&3\\ \hline
\end{array}
$$
where in dimensions $3$ and $6$ the surviving forms are a volume form and a sum of $2$ volume forms on complementary spaces.
\end{lemma}
\end{samepage}

\begin{proof}
Extend a reduced form to dimension $8$ by adding radical coordinates. This preserves and reflects equivalence since passing to the quotient by the radical gives back the reduced form. There are $32$ classes in dimension $8$ including zero, by Hora and Pudl\'ak~\cite{HoraPudlak,HoraPudlak9}. For each extended form compute
$$r_x=\operatorname{rank}A(x,-,-),\qquad q_x=2^{6-r_x},\qquad J(A)=\sum_{x,y\in\mathbb F_2^8}q_xq_yq_{x+y}$$
where $r_x$ is even and at most $6$, since $x$ belongs to the kernel of its contraction. The sum is unchanged by a change of basis. The $31$ supports in \texttt{invariant\_refinements.py} and the zero form have $32$ different values of $J$, as verified by \texttt{forms.py} and \texttt{certificates.py}. This proves exhaustiveness. The number of $x$ with $r_x=0$ is $2^{8-n}$, giving the first row.

For each of $26$ supports the file \texttt{certificates.txt} gives a short list of matrices, stored by their columns. The program \texttt{certificates.py} verifies invertibility, checks the values of $A$ on all triples of columns, and reduces the displayed equations over $\mathbb F_2$. In each case a row $0=1$ results. The lists contain $58$ matrices in all. A single inconsistency excludes every choice of quadratic terms for that support.

For the volume form the octonion commutator is the indicator of independence of the $2$ arguments. For the direct sum it is the sum of the $2$ indicators. Automorphisms of the direct sum preserve the union of the $2$ summands, detected by contraction rank at most $2$, and hence permute them. This proves invariance in both cases. In dimension $8$ the program \texttt{dimension\_eight.py} checks the remaining $3$ forms by exhaustive enumeration. It extends an independent list of images of basis vectors by trying every vector outside their span satisfying the equations on new triples. It discards a partial list if contraction ranks fail to agree at some point of the span. These conditions retain every automorphism, and at full length the triple equations suffice. In each of the $3$ systems the rank and augmented rank are both $27$ in $28$ unknowns, giving $2$ solutions.
\end{proof}

We can now classify the products through dimension $128$.

\begin{samepage}
\begin{theorem}[Classification]\label{thm:small}
For $0\le n\le7$ the algebra $E_f$ has classical symmetry precisely when it is unitarily isomorphic to one of
$$\mathbb C,\qquad \mathbb C^2,\qquad M_2(\mathbb C),\qquad \mathbb O\otimes_{\mathbb R}\mathbb C,\qquad (\mathbb O\otimes_{\mathbb R}\mathbb C)^{\otimes2}$$
of dimensions $1,2,4,8,64$ with the normalized trace metrics on the associative algebras and the octonion basis metrics on the last $2$.
\end{theorem}
\end{samepage}

\begin{proof}
For $\mathbb C$ the unit is fixed. For $\mathbb C^2$ we have $S_2^+=S_2$. Theorem~\ref{rigid} covers the last $2$ algebras. For $M_2(\mathbb C)$, the complexification of $\mathbb H$, a unitary multiplicative matrix preserves the unit and the trace by the column argument in the proof of Lemma~\ref{rg:intrinsic}, and hence acts on the imaginary space $\mathbb C^3$. The cross product there satisfies the norm identity used in Lemma~\ref{lem:four-legs}. The operator $S=2F-1-K$ is therefore an intertwiner, where $K(x\otimes y)=b(x,y)\Omega$. Its eigenvalues are $1$ on traceless symmetric tensors, $-3$ on antisymmetric tensors, and $-2$ on $\Omega$. Evaluating on the $3$ eigenspaces gives
$$F=1-\frac{(S-1)(S+2)}2$$
so the entries commute. The quaternion calculation in \texttt{overlap\_and\_flip.py} checks this spectrum.

Conversely assume that $E_f$ has classical symmetry, and let $R=\operatorname{rad}A$. Suppose first that $n\ge3$ and $R\ne0$, including the case $A=0$. For $k\in R-\{0\}$ and $\varphi\in V^*$ with $\varphi(k)=0$, the map $\rho(x)=x+\varphi(x)k$ belongs to $\operatorname{Aut}(A)$. Since $C_f$ is bilinear on $R\times V$, Theorem~\ref{prop:test} gives
$$\varphi(x)C_f(k,y)+\varphi(y)C_f(k,x)=0$$
for all $x,y$. The linear form $C_f(k,-)$ belongs to the space of such $\varphi$, of dimension $n-1\ge2$. The equation makes $C_f(k,-)$ proportional to every $\varphi\ne0$ in this space, so $C_f(k,-)=0$.

Pulling back the exponent on a complement gives the same associator and commutator. By the phase argument and the Fourier transform on $R$ we obtain $E_f\simeq A'\otimes\mathbb C^s$ with $s=\#R\ge2$, where $A'$ is the product on a complement $V'$ of $R$. If $V'\ne0$, take free copies $u,w$ of the universal representation of the group $V'$, and let the first copy of $A'$ be multiplied by the diagonal matrix $(u_x)$, and the other ones by $(w_x)$. Products between copies vanish, so this matrix preserves multiplication. Its entries do not all commute. If $V'=0$, then $E_f=\mathbb C^s$ with $s\ge8$, whose quantum symmetry group is $S_s^+$ by Wang~\cite{Wang}. Already on $4$ points we can take a direct sum of $2$ magic matrices with first rows $(p,1-p)$ and $(q,1-q)$ for projections $p,q$ which do not commute. Fixing the remaining points gives the contradiction.

For $n\le2$ we have $A=0$. The algebras are $\mathbb C$, $\mathbb C^2$, and, for $n=2$, either $\mathbb C^4$, excluded since $S_4^+\ne S_4$, or $M_2(\mathbb C)$.

It remains to discuss the case $R=0$ with $3\le n\le7$. There are $1,0,1,3,6$ classes of such forms in dimensions $3,4,5,6,7$ by Lemma~\ref{lem:certificate}. In dimension $3$ we have $\operatorname{Aut}(A)=\mathrm{GL}(3,2)$. The commutator of the octonions is invariant, and any other solution differs from it by an invariant alternating bilinear form. It is constant on independent pairs, and evaluating on $(u_1,u_2+u_3)$ forces that constant to be zero. Thus $E_f$ is the complexified octonion algebra. For the sum of $2$ volume forms in dimension $6$, the same argument applies with the group $\mathrm{GL}(3,2)^2$, which fixes only the zero bilinear form. This gives the tensor square. For the other $9$ classes Lemma~\ref{lem:certificate} shows that the equations
$$C_f(\rho x,\rho y)=C_f(x,y)$$
have no common solution among the functions $C_f$ compatible with $A$. This finishes the proof.
\end{proof}

\medskip
\noindent\textit{The products of dimension $256$.} Denote the second and third polars of $P$ by $P''$ and $P'''$. Write $e_2(X)$ for the sum of principal minors of order $2$ of a $3$ by $3$ matrix. For Hermitian matrices over $\mathbb F_4$ the involution is $x\to x^2$, so both $\det$ and $e_2$ take values in $\mathbb F_2$.

For a third example take $V$ to be the sum of $4$ binary planes. Use coordinates $\alpha_1,\alpha_2$ on the first and vectors $v_1,v_2,v_3$ on the others. Set
$$\lambda_1=\alpha_1,\qquad\lambda_2=\alpha_2,\qquad\lambda_3=\alpha_1+\alpha_2,\qquad P_*(x)=\sum_{j=1}^3(1+\lambda_j)\mathbf1_{v_j\ne0}$$
where $\mathbf1_{(u,v)\ne0}=u+v+uv$ in the binary field. The third polar is $\sum_j\lambda_j\wedge\omega_j$ with $\omega_j$ the area form on plane $j$.

\begin{samepage}
\begin{proposition}\label{thm:eight}
Suppose $n=8$ and $E_f$ has classical symmetry. Up to a linear change of coordinates, $A=P'''$ and $C_f=P''$ or $(P+Q)''$ in one of the following rows.
$$
\begin{array}{|l|cc|r|}\hline
 V&P&Q&\#\operatorname{Aut}(A)\\ \hline
 \mathfrak{sl}_3(\mathbb F_2)&\det&e_2&336\\
 \text{Traceless Hermitian }3\times3\text{ matrices over }\mathbb F_4&\det&e_2&432\\
 (\mathbb F_2^2)^4&P_*&\alpha_1\alpha_2&82944\\ \hline
\end{array}
$$
All $6$ commutators pass the invariance test of Theorem~\ref{prop:test}.
\end{proposition}
\end{samepage}

\begin{proof}
The radical argument in Theorem~\ref{thm:small} applies without an upper bound on $n$. Thus $A$ is reduced. Taking third differences on basis triples gives $J=712924,496348,2593600$ respectively, identifying the $3$ surviving supports of Lemma~\ref{lem:certificate}. The enumeration in \texttt{dimension\_eight.py} gives the indicated orders and tests $P''$ and $(P+Q)''$ on the basis pairs for every automorphism. The $2$ solutions differ since $Q''\ne0$, and the dimension calculation in that lemma proves completeness.
\end{proof}

For the first row, polarizing the determinant on traceless matrices gives the Lie algebra form
$$A(x,y,z)=\operatorname{tr}(xyz)+\operatorname{tr}(xzy)=\operatorname{tr}(x[y,z])$$
since the terms containing the trace of an individual matrix vanish. In the Hermitian case the same expression is fixed by the field involution, which interchanges the traces by reversing the products.

The last row too has a direct octonion interpretation. In the doubling of the quaternions the square exponent in coordinates $(\lambda,v)$ is $\lambda+(1+\lambda)\mathbf1_{v\ne0}$. Take $3$ factors and keep the labels of even total parity, so that $\lambda_1+\lambda_2+\lambda_3=0$. Summing the exponents now gives $P_*$. The second product is obtained by the cocycle $(-1)^{\alpha_1(x)\alpha_2(y)}$ on these same labels.

\medskip
\noindent\textit{Recovering the flip.} In each row put $P_\varepsilon=P+\varepsilon Q$ with $\varepsilon\in\mathbb F_2$. The invariance test only considers matrices supported on graphs of linear maps. To handle arbitrary operator entries, we recover the flip on a generating space.

\begin{samepage}
\begin{theorem}\label{thm:flip256}
All $6$ products of dimension $256$ with square maps $P_\varepsilon$ have classical symmetry.
\end{theorem}
\end{samepage}

\begin{proof}
The overlap of the $2$ bracketings at grade $x$ is
$$\sum_{y,z}(-1)^{A(x,y,z)}=256^2 2^{-r_x},\qquad r_x=\operatorname{rank}A(x,-,-)$$
by summing first over $z$ as in Proposition~\ref{prop:overlap}. Hence the rank projections intertwine. Only $0$ has rank zero, so multiplicativity fixes the unit.

Starting with $c(x)=r_x$ refine the colors twice. At each step record the old color and the sorted list of pairs $((i,j),n_{ij}(x))$ with positive counts
$$n_{ij}(x)=\#\{y:c(y)=i,\ c(x+y)=j\}$$
Number the distinct records in increasing lexicographic order from $0$. The new projections intertwine since $m(P_i\otimes P_j)m^*$ is diagonal with entries $n_{ij}(x)$ for the old projections $P_i,P_j$. Write $V_i$ for the final color spaces. In table order choose $W=V_w$ as follows.
$$\begin{array}{|c|ccc|}\hline
 &\text{Matrices}&\text{Hermitian matrices}&\text{Even cube}\\ \hline
 w&1&1&3\\
 \dim W&21&12&48\\
 \dim_{\mathbb F_2}\langle x:c(x)=w\rangle&8&8&8\\ \hline
\end{array}$$
Thus the grades in $W$ span and $W$ generates the algebra.

Write $b$ for the unit coefficient of the product, so $b(e_x,e_y)=\delta_{xy}(-1)^{P_\varepsilon(x)}$. For final projections $P_i$ define $T_{pqi}:W\otimes W\to V_p\otimes V_q$ by
$$b^{\otimes2}(T_{pqi}(x\otimes y),z\otimes v)=b(P_i(yv),P_i(zx)),\qquad z\in V_p,\quad v\in V_q$$
for $x,y\in W$. Since the unit is fixed, $b$ intertwines. Its adjoint is the inverse cup as the diagonal entries are signs. Insert cups on either side of $x,y$, giving the order $z,z,x,y,v,v$ with $z,v$ summed. Multiply $zx$ and $yv$, project both onto $V_i$ and contract by $b$. Project the outer legs onto $V_p,V_q$. This gives $T_{pqi}$ by ordered compositions, so it intertwines. Put
$$[pqij]=T_{pqi}^*T_{pqj}+T_{pqj}^*T_{pqi}$$
counting both terms also when $i=j$. For example, on the $12$ generators of the Hermitian product with $\varepsilon=1$ the flip is given by
$$2F=[0311]-[1100]-[1101]+[1111]$$
on the tensor square. The tables give the coefficients of $kF$ in this notation. In each pair of columns the order is $\varepsilon=0,1$. For the even cube put $s=(-1)^\varepsilon$.
$$\begin{array}{|c|rr|rr|}\hline
 &\multicolumn{2}{c|}{\text{Matrices}}&\multicolumn{2}{c|}{\text{Hermitian}}\\
 k&4&12&6&2\\ \hline
 0011&0&-12&-8&0\\
 0111&2&-6&2&0\\
 0311&1&-9&3&1\\
 0511&2&-6&0&0\\
 1100&-6&-6&-3&-1\\
 1101&-2&2&1&-1\\
 1103&-2&4&0&0\\
 1111&2&2&1&1\\
 1113&0&2&0&0\\
 1133&0&2&0&0\\
 1311&1&3&0&0\\
 1313&1&3&0&0\\
 1433&1&3&0&0\\
 2244&0&0&2&0\\ \hline
\end{array}
\qquad
\begin{array}{|c|r|c|r|}\hline
 \multicolumn{4}{|c|}{\text{Even cube},\quad k=96}\\ \hline
 0133&-10&3302&16\\
 0233&16&3305&-32s\\
 0533&-32s&3311&2\\
 1133&2&3312&-2\\
 1233&-2&3313&-8s\\
 1333&-8s&3315&8s\\
 1533&8s&3333&3\\
 3301&-10&3335&-3\\
 3533&-3&3535&3\\ \hline
\end{array}$$
The label $pqij$ in each row denotes the corresponding operator $[pqij]$.

Take the standard factor $f$ for $P_\varepsilon$, linear in its second variable. Each monomial $x_a x_b x_c$ contributes $x_a x_b y_c+x_a x_c y_b+x_b x_c y_a$, each $x_a x_b$ with $a<b$ contributes $x_a y_b$, and $x_a$ contributes $x_a y_a$. On the diagonal this gives $P_\varepsilon$. The coboundary of a cubic term is the determinant in the indicated $3$ coordinates, and the other terms have zero coboundary. This realizes every product in the list.

For each total grade $t$ take columns $x$ with $c(x)=c(x+t)=w$ and rows $z$ with $c(z)=p$, $c(z+t)=q$. Putting $y=x+t$ and $v=z+t$, the matrix of $T_{pqi}$ in this block is
$$\mathbf1_{c(x+z)=i}(-1)^{f(y,v)+f(z,x)+P_\varepsilon(x+z)+P_\varepsilon(z)+P_\varepsilon(v)}$$
on these rows and columns. The last $2$ signs come from the outer cups. Write $M_{pqi}(t)$ for this real matrix and $a_{pqij}$ for the tabulated coefficients. The exact test in each grade is
$$\sum_{pqij}a_{pqij}\big(M_{pqi}(t)^t M_{pqj}(t)+M_{pqj}(t)^t M_{pqi}(t)\big)=k\big(\delta_{x',x+t}\big)_{x',x}$$
where the superscript denotes transpose. The flip sends $(x,x+t)$ to $(x+t,x)$. The program \texttt{flip256.py} verifies this identity for all $256$ values of $t$.

Thus the flip intertwines on $W\otimes W$. As in Lemma~\ref{lem:coefficients}, the entries on $W$ commute. Every basis vector is a signed product of vectors from $W$ with fixed bracketing, so multiplicativity gives commutation everywhere.
\end{proof}

To distinguish the products, first use the multiplicities of the contraction ranks. Within each pair, the trace of the product with the order of the inputs reversed gives a second invariant.

\begin{samepage}
\begin{corollary}\label{cor:eleven}
Up to unitary isomorphism there are exactly $11$ binary sign products with classical symmetry for $0\le n\le8$, of which $6$ have dimension $256$.
\end{corollary}
\end{samepage}

\begin{proof}
Theorem~\ref{thm:small}, Proposition~\ref{thm:eight} and Theorem~\ref{thm:flip256} give the list. The overlap spectrum and the scalar
$$s_\varepsilon=\operatorname{Tr}(mFm^*)=\sum_{x,y}(-1)^{P_\varepsilon(x)+P_\varepsilon(y)+P_\varepsilon(x+y)}$$
are invariant under unitary changes of basis, since $F$ commutes with the tensor square of an ordinary change of basis. The formula follows by taking the scalar product of $e_xe_y$ with $e_ye_x$. For the $3$ rows in order, counting the grades of ranks $0,2,4,6$ and summing the signs gives
$$
\begin{array}{|l|rrrr|rr|}\hline
 &0&2&4&6&s_0&s_1\\ \hline
 \text{Matrices}&1&0&49&206&5632&1024\\
 \text{Hermitian matrices}&1&0&21&234&5632&-2048\\
 \text{Even cube}&1&9&102&144&-704&5440\\ \hline
\end{array}
$$
so the first $4$ columns separate the rows and the last $2$ distinguish the members of each pair. The other $5$ products already have distinct dimensions.
\end{proof}

\section{Computational checks}

The programs are available on the authors' GitHub pages. From the folder containing the scripts, run \texttt{python3 -B check.py} with Python 3.11 or later and NumPy, leaving assertions enabled. Compare the output with \texttt{verified.txt}. The script checks the original records \texttt{cpu2.json}, \texttt{orbits.json} and \texttt{rigid.txt}, then runs the independent calculations. With CuPy and a CUDA device, the option \texttt{-{}-cuda} adds the comparison with \texttt{gpu.json}.

\medskip
\noindent\textit{Multiplication and the flip.} The program \texttt{gpu.py} computes the products directly in a cyclic Fano basis on a GeForce RTX 3050. At $d=3$ all $512^3$ triples give the spectrum
$$\begin{array}{|c|rrrr|}\hline
 k&0&1&2&3\\ \hline
 64^3\,4^{-k}&262144&65536&16384&4096\\
 \dim W_k&1&21&147&343\\ \hline
\end{array}$$
as predicted by Proposition~\ref{prop:overlap}. The CPU program \texttt{cpu2.py} computes the spectrum independently using Cayley-Dickson signs. It also tests the flip identity and the $2$-dimensional solution of Section~\ref{sec:examples}.

Using the binary arithmetic of \texttt{cubics.py}, the program \texttt{overlap\_and\_flip.py} checks the overlaps at $d=1,2,3$ and the quaternion spectrum. At $d=2$ it checks all $196^2=38416$ entries of the flip identity of Proposition~\ref{prop:recover} by integer arithmetic.

\medskip
\noindent\textit{Twists and amplifications.} The program \texttt{orbits.py} enumerates the orbits and minimum sizes at $d=1,2$. At $d=1$ the calculation in \texttt{strata.py} uses $168$ basis changes and $16$ subspaces. The $2688$ choices give $512$ distinct supports. For the rank-$2$ self-twist, $30,297,185$ supports give sizes $1,2,4$ respectively. The same program checks the signs on $200$ coefficient relations and computes the dimensions in Lemma~\ref{lem:tower} by numerical linear algebra, with singular value threshold $10^{-9}$. The file \texttt{rigid\_amplification.py} checks $8192$ multiplication identities for $16$ examples of the matrix model, with coefficient dimension at most $16$.

\medskip
\noindent\textit{Character moments.} The program \texttt{compound\_poisson.py} takes the moments $a_0,\ldots,a_9$ as input. For $d=1,2,3$ the first discrepancies from the classical limit are $3,15,105$ at orders $4,6,8$. The program also compares both partition sums with independent cumulant recursions.

\medskip
\noindent\textit{Classification.} The finite part of the proof in Section~\ref{sec:finite} uses exact calculations. The file \texttt{invariant\_refinements.py} lists the $31$ reduced supports. The program \texttt{certificates.py} uses \texttt{forms.py} for the rank sums and verifies all $58$ automorphisms in \texttt{certificates.txt}. A column is encoded by an integer with the first coordinate in the lowest bit. The verification is deterministic and independent of the search for these matrices.

The program \texttt{dimension\_eight.py} enumerates the $3$ stabilizers, verifies the invariant commutators and checks the ranks of the linear systems. The file \texttt{flip256.py} constructs the products from the $6$ square maps, checks the spans of the generating spaces and verifies every entry of the flip identities within each total grade. The numbers of entries per choice of sign are $1785$, $408$ and $30720$, in the order of Proposition~\ref{thm:eight}. Entries between different total grades vanish by the grading. The same calculation gives the invariants of Corollary~\ref{cor:eleven}.

\begingroup
\small\raggedright

\endgroup

\medskip
\noindent
\begin{minipage}{\linewidth}
\noindent TB: Researcher, Cergy. \href{https://github.com/teobanica}{github.com/teobanica}, \href{mailto:teo.banica@gmail.com}{teo.banica@gmail.com}\\
SPM: Researcher, Medellin. \href{https://github.com/sapinedamo}{github.com/sapinedamo}, \href{mailto:sapinedamoscience@gmail.com}{sapinedamoscience@gmail.com}
\end{minipage}
\end{document}